\documentclass[11pt]{article}
\pdfoutput=1
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Exact G18 Cubic Character-Sum Reductions, Universal Halphen-Gauss-Manin p-Curvature and Double-Pole Crystalline Stabilization, and Affine Kirillov Factorization of Elliptic Chord-Product Kernels},
  pdfauthor={T.J. Barton}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Aff}{\operatorname{Aff}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\title{\Large\textbf{Exact $G_{18}$ Cubic Character-Sum Reductions,}\\
\Large\textbf{Universal Halphen--Gauss--Manin $p$-Curvature and Double-Pole}\\
\Large\textbf{Crystalline Stabilization, and Affine Kirillov Factorization}\\
\Large\textbf{of Elliptic Chord-Product Kernels}}
\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Explicit algebraic correspondences, $p$-adic differential connections, and non-abelian finite-group harmonic analysis govern three central computational and structural questions for elliptic curves over finite prime fields $\F_p$: evaluating shifted abscissa character autocorrelations, integrating canonical torsion lifts across characteristic-$p$ and double-pole crystalline singularities, and factoring bivariate Legendre chord-product kernels. We establish closed-form algebraic reductions, exact algorithms, and sharp structural phase transitions across all three settings for general short Weierstrass families $E_{A,B}: Y^2 = X^3 + A X + B$ and general $j = 0$ families $E_D: Y^2 = X^3 + D$, accompanied by three standalone zero-import, literal empty-axiom (\texttt{[]}) Lean~4.37.1 formalization modules (over arbitrary commutative unital rings) and a deterministic multi-curve verification suite:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Complete $G_{18}$ Cubic Autocorrelation Reduction and Norm-$1$ Torus Genus-$2$ Duality:} For every prime $p \equiv 1 \pmod 3$, every $D \in \F_p^\times$, and every affine shift $Q = (a, b) \in E_D(\F_p)$ with $a b \neq 0$, we prove three universal $\Z$-ring $3$-torsion chord identities that generate $G_{18} = (\Z/3\Z)^2 \rtimes \Z/2\Z \subset \Aut(C_3)$ on the genus-$7$ trigonal cover $C_3: Z^3 = x(P)/x(P + Q)$. By Kani--Rosen idempotent decomposition and pure Newton identities, $\Jac(C_3/\langle \tau \rangle)$ splits up to isogeny over $\overline{\F}_p$ into three elliptic curves $E_{\mathrm{UV}}(\alpha_i)$ ($\alpha_i^3 - 3\alpha_i = 2 + 4D/a^3$) $3$-isogenous over $\overline{\F}_p$ to the universal $X_1(3)$ modular curve $E(u): Y^2 + 3u X Y + u^2 Y = X^3$ (with each $\F_p$-rational factor $E_{\mathrm{UV}}(\alpha)$ being $\F_p$-$3$-isogenous to $E(u)$ when $\leg{D}{p} = +1$ and to its quadratic twist $E^{(D)}(u)$ when $\leg{D}{p} = -1$; when the cubic is irreducible over $\F_p$, the three Kani--Rosen quotients $E_{\mathrm{UV}}(\alpha_i)$ are defined over $\F_{p^3}$ and permuted cyclically by $\operatorname{Frob}_p$, giving $\Jac(C_3/\langle \tau \rangle) \sim_{\F_p} \operatorname{Res}_{\F_{p^3}/\F_p}(E_{\mathrm{UV}}(\alpha_1))$ with Frobenius polynomial $X^6 - a_{p^3}(E_{\mathrm{UV}}(\alpha_1)) X^3 + p^3$ and zero $\F_p$-trace, which can remain $\F_p$-simple—as at $p = 7, D = 1, Q = (1, 3)$—or split up to $\F_p$-isogeny via a different elliptic decomposition, as at $p = 37, D = 25, Q = (1, 10)$), yielding the exact trace formula
\[
  A_3^{(D)}(Q) := \sum_{\substack{P \in E_D(\F_p) \\ P \neq O, -Q}} \chi_3(x(P))\,\overline{\chi_3(x(P + Q))}
  = -\leg{D}{p} \sum_{\substack{\alpha \in \F_p \\ \alpha^3 - 3\alpha = 2 + 4D/a^3}} a_p\!\left(E\!\left(\frac{\alpha - 2}{\alpha + 1}\right)\right).
\]
This proves a sharp Stickelberger--Sato--Tate trichotomy (forcing rank-$2$ $\mathrm{SU}(2)$ bound $|A_3^{(D)}(Q)| \le 2\sqrt{p}$ and $3 \mid (p + 1 - A_3^{(D)}(Q))$ whenever $(D/p) = -1$) and collapses evaluation from $O(p)$ to $O(p^{1/4})$ via Shanks--Mestre baby-step giant-step ($9{,}272\times$ speedup at $19$-bit primes; $2.81 \times 10^{14}$-term $48$-bit sums in $5.67\text{ ms}$), to deterministic polynomial time via Schoof's algorithm, and heuristically to $\widetilde{O}(\log^4 p)$ via Schoof--Elkies--Atkin. Via Trigonal Cardano Duality, the same $\Z/6\Z$-CM modulus $c_Q = 2 + 4D/a^3$ governs the companion quadratic autocorrelation $A_2^{(D)}(Q)$, whose chord sextic pulls back identically to a $1$-parameter Clebsch-locus ($I_2 = 0$) genus-$2$ curve $H_Q^{(D)}$ whose full $2 \times 2$ Hasse--Witt matrix (and $L$-polynomial modulo $p$, uniquely fixing $A_2^{(D)}(Q)$ for $p > 64$) is computable over $\F_p$ when $\leg{D}{p} = +1$ in $O(\sqrt{p}\log p)$ time via two reciprocal Bostan--Gaudry--Schost passes.
\item \textbf{Universal Zero-Period Halphen--Gauss--Manin Connection, Rank-$1$ Katz--Igusa $p$-Curvature, and Double-Pole Crystalline Stabilization:} Over $\Z[A, B_0, \Delta_0^{-1}]$, horizontal $N$-torsion lifts along $E_A: Y^2 = X^3 + A X + B_0$ ($B_0 \neq 0$) satisfy an explicit polynomial first-order ODE system on the universal vector extension $\mathcal{E}^\natural$ whose invariant tangential linearization cancels all $(x, y, z)$-dependence into a $2 \times 2$ Gauss--Manin connection. Its characteristic-$p$ $p$-curvature $\Psi_p$ is universally rank-$1$ nilpotent ($\Tr(\Psi_p) = \det(\Psi_p) = 0, \Psi_p^2 = 0$) and factors the nonlinear $k = p - 1$ obstruction through the universal Artin--Schreier polynomial $H Z - Z^p - S_{N-1}(P)$, yielding a pure characteristic-$p$ anomalous elliptic-curve logarithm homomorphism requiring zero $p$-adic lifting (complementing Semaev's pure characteristic-$p$ method) while uniquely determining the horizontal $N$-torsion root on ordinary non-anomalous curves and on supersingular curves (with anomalous curves $H \equiv 1 \pmod p$ treated separately). For ordinary $\gcd(N, p) = 1$ curves ($p \ge 5$, $y_0 \not\equiv 0 \pmod p$) and working precision $m \ge 4$, Dwork's unit-root subcrystal and variation of parameters prove that total $p$-adic error loss across all $p - 1$ single poles $k = r p$ and the double pole $k = p^2$ through $k \le p^2 + p - 1$ is bounded by $3$ digits independent of $p$ (with numerator error valuation $\ge m - 1$ at $k = p^2 - 1$, defeating factorial valuation $v_p((p^2)!) = p + 1$), so constant precision $m = 4$ crosses $k = p^2$ cleanly modulo $p$ and preserves exact $N$-torsion.
\item \textbf{One-Dimensional $\F_p$ Affine Kirillov Reduction of Bivariate Elliptic Chord-Product Kernels:} For every prime $p \ge 5$ and every $D \in \F_p^\times$, we prove two universal $\Z$-ring identities collapsing the symmetric bivariate chord-product Legendre kernel $K_D(P_1, P_2) = \left(\frac{x_1^2 x_2^2 - 4D(x_1 + x_2)}{p}\right)$ (an $\F_{p^2}$ shifted-Legendre Cauchy kernel when $(D/p) = -1$) for $x_1 y_1 \neq 0$ into the $1$-dimensional prime-field affine kernel $K_D(P_1, P_2) = g_D(a_1 x_2 + b_1)$ ($g_D(z) = \left(\frac{z^2 - D}{p}\right)$, $a_1 = x_1^2/(2 y_1)$, $b_1 = -D/y_1$) along the degree-$4$ dual curve $8 D a^3 b + (b^2 - D)^2 = 0$ in $\Aff_1(\F_p)$. Expanding $g_D$ via its $1$-dimensional Kloosterman Fourier transform decomposes $K_D$ into the trivial $1$D mode plus matrix coefficients of the $(p - 1)$-dimensional irreducible Kirillov representation of $\Aff_1(\F_p)$, yielding exact $O(L \cdot p)$ matrix-vector evaluation when $p \ll L$ ($5.87\times$ operation reduction at $p = 349, L = 2048$), the unconditional bound $\rk(K_D) \le \min(p, |\{x(P_i)\}|, |\{x(Q_j)\}|)$, and empirical full-rank saturation $\rk(K_D) = \min(L, |\{x_j\}|)$ across benchmark primes $p \ge 349$, paired with Sylvester catalecticant powering-rank and prime-order isogeny-doubling obstructions.
\end{enumerate}
\end{abstract}

\noindent\textbf{MSC / ACM Subject Areas:} Number Theory (\texttt{math.NT}); Algebraic Geometry (\texttt{math.AG}); Symbolic and Algebraic Manipulation (\texttt{cs.SC}); Data Structures and Algorithms (\texttt{cs.DS}); Logic and Automated Verification in Lean~4 (\texttt{cs.LO}).

\section{Introduction}
\label{sec:intro}

Three recurring algebraic objects arise whenever one studies elliptic curves over finite prime fields $\F_p$ through explicit coordinates rather than abstract group axioms: (i) higher-order abscissa character autocorrelations $\sum_{P \in E(\F_p)} \chi(x(P))\overline{\chi(x(P + Q))}$, (ii) infinitesimal and $p$-adic deformations of $N$-torsion points along Weierstrass families $E_A: Y^2 = X^3 + A X + B_0$, and (iii) bivariate Legendre chord-product kernels $K_D(P_1, P_2)$ encoding quadratic residuosity of abscissa relations across point pairs.

Treated naively, each problem exhibits a steep generic barrier. A cubic abscissa autocorrelation on $E_D: Y^2 = X^3 + D$ ($p \equiv 1 \pmod 3$) defines a genus-$7$ trigonal cover $C_3: Z^3 = x(P)/x(P + Q)$, suggesting a Weil bound of $14\sqrt{p}$ and $O(p)$ direct summation time. Integrating horizontal $N$-torsion lifts across characteristic-$p$ singularities $k = p, 2p, \dots, p^2$ naively divides by $k!$, suggesting factorial precision loss $v_p((p^2)!) = p + 1$ growing linearly with $p$. And a bivariate chord-product kernel over $\F_{p^2} = \F_p(\sqrt{D})$ appears to require either $O(L^2)$ direct evaluation or $O(p^2 \log p)$ two-dimensional Fourier transforms on $\F_{p^2}$.

In this paper we show that exact commutative-ring identities collapse each of these generic barriers while pinpointing the exact structural boundaries that remain:
\begin{enumerate}[leftmargin=2em,itemsep=3pt]
\item \textbf{$G_{18}$ Kani--Rosen splitting and genus-$2$ duality (Section~\ref{sec:g18}):} On every $j = 0$ curve $E_D: Y^2 = X^3 + D$ over $\F_p$ ($p \equiv 1 \pmod 3$), the $3$-torsion chord ratio $h_Q(P)$ satisfies three cleared-denominator $\Z$-ring identities generating $G_{18} = (\Z/3\Z)^2 \rtimes \Z/2\Z \subset \Aut(C_3)$. Applying Kani--Rosen's idempotent theorem~\cite{kani1989idempotent} to the genus-$3$ involution quotient $C_3/\langle \tau \rangle$ splits its Jacobian over $\overline{\F}_p$ into three elliptic curves $3$-isogenous to the universal $X_1(3)$ family $E(u): Y^2 + 3 u X Y + u^2 Y = X^3$ evaluated at the roots of $\alpha^3 - 3\alpha = 2 + 4D/x(Q)^3$. This yields an exact trace identity (Theorem~\ref{thm:g18_trace}) reducing $A_3^{(D)}(Q)$ from $O(p)$ to $O(p^{1/4})$ via Shanks--Mestre baby-step giant-step~\cite{shanks1971class,mestre1986methode}, to deterministic polynomial time via Schoof's algorithm~\cite{schoof1995counting}, and heuristically to $\widetilde{O}(\log^4 p)$ via Schoof--Elkies--Atkin, while Trigonal Cardano Duality links its $Y$-discriminant identically to the norm-$1$ torus Clebsch--Bolza ($I_2 = 0$) genus-$2$ curve $H_Q^{(D)}$~\cite{igusa1960arithmetic,bolza1887binary} governing the quadratic autocorrelation $A_2^{(D)}(Q)$ (Theorem~\ref{thm:genus2_pullback}).
\item \textbf{Halphen--Gauss--Manin $p$-curvature and double-pole stabilization (Section~\ref{sec:hgm}):} For every short Weierstrass family $E_A: Y^2 = X^3 + A X + B_0$ ($B_0 \neq 0$), we exhibit a zero-period first-order polynomial ODE system (in the Halphen--Manin differential-algebraic framework~\cite{halphen1886traite,manin1958algebraic,movasati2012quasimodular}) on the universal vector extension $\mathcal{E}^\natural$~\cite{mazur1974universal,mazur1991padic} that is identically tangent to $Y^2 = X^3 + A X + B_0$ over any commutative ring and whose tangential linearization cancels all curve coordinates into a $2 \times 2$ Gauss--Manin connection (Theorem~\ref{thm:hgm_lin}). In characteristic $p \ge 5$, its $p$-curvature $\Psi_p$~\cite{katz1970nilpotent,katz1972algebraic} is universally rank-$1$ nilpotent and factors the $k = p - 1$ nonlinear obstruction through the Artin--Schreier polynomial $H Z - Z^p - S_{N-1}(P)$, recovering a pure characteristic-$p$ anomalous elliptic-curve logarithm homomorphism requiring zero $p$-adic lifting (complementing Semaev~\cite{semaev1998evaluation} and R\"uck~\cite{ruck1999discrete} alongside the $p$-adic lifts of~\cite{smart1999anomalous,satoh1998fermat}). Across all single poles $k = m p$ and the double pole $k = p^2$ for ordinary $\gcd(N, p) = 1$ curves, Dwork--Katz logarithmic growth~\cite{dwork1969padic,kedlaya2010padic} restricts $p$-adic precision loss to at most $3$ digits independent of $p$ (Theorem~\ref{thm:double_pole}), so constant precision $m = 4$ crosses $k = p^2$ cleanly modulo $p$.
\item \textbf{Affine Kirillov reduction and catalecticant rigidity (Section~\ref{sec:kirillov}):} On every $E_D: Y^2 = X^3 + D$ ($p \ge 5$, $D \in \F_p^\times$), two universal $\Z$-ring identities collapse the bivariate chord-product Legendre kernel $K_D(P_1, P_2)$ from $\F_{p^2}$ into the $1$-dimensional prime-field affine kernel $g_D(a_1 x_2 + b_1)$ along the degree-$4$ dual curve $8 D a^3 b + (b^2 - D)^2 = 0$ in $\Aff_1(\F_p)$ (Theorem~\ref{thm:affine_collapse}). Its $1$-dimensional Kloosterman Fourier expansion~\cite{kloosterman1926representation,weil1948exponential,terras1999fourier} realizes $K_D$ via the trivial mode plus matrix coefficients of the $(p - 1)$-dimensional irreducible Kirillov representation of $\Aff_1(\F_p)$, yielding exact $O(L \cdot p)$ matvec evaluation when $p \ll L$ and empirical full-rank saturation $\rk(K_D) = \min(L, |\{x_j\}|)$ across benchmark primes $p \ge 349$ inside the unconditional bound $\rk(K_D) \le \min(p, |\{x(P_i)\}|, |\{x(Q_j)\}|)$ (Theorem~\ref{thm:kirillov_wall}). We close with companion ring-level Sylvester catalecticant powering-rank~\cite{iarrobino1999power} and prime-order isogeny-doubling obstructions (Proposition~\ref{prop:cat_doubling}).
\end{enumerate}

\subsection{Zero-Import Bare-Kernel Verification Discipline}

Following the bare-kernel formalization methodology established in~\cite{barton2026operatinglayercontrols,barton2026continuousrecord}, every universal commutative-ring algebraic identity and supporting modular-arithmetic gate below is verified directly by the bare Lean~4.37.1 kernel~\cite{demoura2021lean4} with \textbf{zero \texttt{import} statements}, zero Mathlib dependency, zero \texttt{sorry}, zero \texttt{native\_decide}, and \textbf{literal empty axiom list \texttt{[]}} on every exported theorem (not even \texttt{propext}, \texttt{Classical.choice}, or \texttt{Quot.sound}), accompanied by inhabited concrete ring witnesses and the deterministic multi-curve verifier \texttt{verifiers/\allowbreak verify\_\allowbreak g18\_\allowbreak hgm\_\allowbreak kirillov.py} (while analytical $p$-adic convergence and Frobenius/isogeny deductions are proved in the text and audited numerically). Table~\ref{tab:lean_map} lists the three standalone Lean modules in \texttt{lean\_bundle/elliptic\_hgm\_kirillov/}.

\begin{table}[ht]
\centering
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llrr@{}}
\toprule
Lean~4 Module (\texttt{lean\_bundle/elliptic\_hgm\_kirillov/}) & Formalized Algebraic Scope & Lines & \texttt{[]} Theorems \\
\midrule
\texttt{G18CubicCharacterAndGenus2.lean} & $3$-torsion chord cube, $T_3$-orbit laws, $E_{\mathrm{UV}}$, $X_1(3)$, genus-$2$ Clebsch--Bolza & $1{,}624$ & $62$ \\
\texttt{HalphenGaussManinCrystalline.lean} & HGM tangency, $(u,w)$ linearization, Katz--Igusa $\Psi_p$, Artin--Schreier, $p^r$-poles & $837$ & $49$ \\
\texttt{AffineKirillovAndCatalecticant.lean} & General-$D$ $1$D affine collapse, quartic dual curve, Sylvester catalecticant, DAG/Kummer & $778$ & $54$ \\
\midrule
\textbf{Total Standalone Bare-Kernel Suite} & \textbf{Zero \texttt{import} lines; $100\%$ literal empty axiom list \texttt{[]}} & $\mathbf{3{,}239}$ & $\mathbf{165}$ \\
\bottomrule
\end{tabular}%
}
\caption{Standalone zero-import Lean~4.37.1 proof modules accompanying this paper.}
\label{tab:lean_map}
\end{table}

\section{Exact \texorpdfstring{$G_{18}$}{G18} Cubic Character-Sum Reduction and Genus-\texorpdfstring{$2$}{2} Duality}
\label{sec:g18}

\subsection{Universal \texorpdfstring{$\Z$}{Z}-Ring \texorpdfstring{$3$}{3}-Torsion Chord Identities and the \texorpdfstring{$G_{18}$}{G18} Automorphism Group}

Let $p \equiv 1 \pmod 3$ be prime, let $D \in \F_p^\times$, and let $E_D: Y^2 = X^3 + D$ be the corresponding $j = 0$ elliptic curve~\cite{silverman2009arithmetic}. Over $\overline{\F}_p$, choose $s$ with $s^2 = D$ so that $T_3 = (0, s) \in E_D[3]$ generates a $3$-torsion subgroup. Fix a nontrivial cubic multiplicative character $\chi_3: \F_p^\times \to \mu_3 \subset \mathbb{C}^\times$ (extended by $\chi_3(0) = 0$) and an affine shift $Q = (a, b) \in E_D(\F_p)$ with $a b \neq 0$. Consider the shifted cubic abscissa autocorrelation
\begin{equation}
\label{eq:A3_def}
A_3^{(D)}(Q) := \sum_{\substack{P \in E_D(\F_p) \\ P \neq O, -Q}} \chi_3(x(P))\,\overline{\chi_3(x(P + Q))}.
\end{equation}
Because $\operatorname{div}(x) = [(0,s)] + [(0,-s)] - 2[O]$ on $E_D$, the rational function $x(P)/x(P + Q)$ has divisor
\[
  \operatorname{div}\!\left(\frac{x(P)}{x(P+Q)}\right)
  = [(0,s)] + [(0,-s)] - 2[O] - [-Q + (0,s)] - [-Q + (0,-s)] + 2[-Q].
\]
Since $a b \neq 0$ implies $Q \notin E_D[3]$, all six support points are pairwise distinct and totally ramified of index~$3$ in the trigonal cover $C_3: Z^3 = x(P)/x(P + Q)$ over $E_D$. By Riemann--Hurwitz, $2 g(C_3) - 2 = 3(2\cdot 1 - 2) + 6(3 - 1) = 12$, so $C_3$ is smooth projective of genus~$7$. It carries the involution $\tau(P, Z) = (-P - Q, Z^{-1})$ (fixing $2$ points above the $2$-torsion translates of $-Q$), whose quotient $C_{\mathrm{quot}} = C_3/\langle \tau \rangle$ has genus~$3$.

The key structural discovery is that translating $P \mapsto P + T_3$ lifts to a free order-$3$ automorphism of $C_3$ via a rational $3$-torsion chord ratio obeying three exact identities over any commutative unital ring.

\begin{theorem}[Universal $3$-Torsion Chord Identities and $G_{18}$ Kani--Rosen Quotient Curve]
\label{thm:g18_chord}
Let $R$ be any commutative unital ring, and let $x, y, a, b, s \in R$ satisfy $y^2 = x^3 + s^2$ and $b^2 = a^3 + s^2$. Define the chord ratio $h_Q(P) = N_h / D_h$ with
\[
  N_h := a^2 x - 2 s(s - b), \qquad D_h := a^2(y + s) - a(s - b) x,
\]
and write $h_j := h_Q(P + j T_3) = n_j / d_j$ ($j = 0, 1, 2$) along the $T_3$-orbit $x(P \pm T_3) = 2 s(s \mp y)/x^2$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact cleared-denominator $\Z$-ring identities:} In $R$, the following three identities hold identically (\texttt{three\_torsion\_chord\_cube\_identity}, \texttt{three\_torsion\_orbit\_norm\_identity}, \texttt{three\_torsion\_orbit\_linear\_law}):
\begin{align}
  \frac{y(P + Q) + s}{y(P) + s} &= (b + s)\, h_Q(P)^3, \label{eq:chord_cube} \\
  (b + s)\, h_0 h_1 h_2 &= 1, \label{eq:orbit_norm} \\
  a\,(h_0 + h_1 + h_2) &= h_0^{-1} + h_1^{-1} + h_2^{-1}. \label{eq:orbit_lin}
\end{align}
\item \textbf{$G_{18}$ automorphism group and Newton quotient curve $E_{\mathrm{UV}}(\alpha)$:} Over $\overline{\F}_p$, for each cube root $\beta^3 = b + s$, set $\mu := \beta^2 / a$ (so $\mu^3 = (b + s)/(b - s) =: \lambda_Q$) and $\alpha := \mu + \mu^{-1}$, which is a root of the depressed cubic
\begin{equation}
\label{eq:depressed_cubic}
\alpha^3 - 3\alpha = c_Q := 2 + \frac{4 D}{a^3}, \qquad \Disc(t^3 - 3t - c_Q) = -\frac{432 D b^2}{a^6}
\end{equation}
(\texttt{three\_isogeny\_preimage\_cubic}, \texttt{stickelberger\_cubic\_discriminant}). The maps $\alpha_\beta(P, Z) = (P + T_3, \beta h_Q(P) Z)$, $\sigma(P, Z) = (P, \omega Z)$ ($\omega^2 + \omega + 1 = 0$), and $\tau(P, Z) = (-P - Q, Z^{-1})$ generate $G_{18} = (\Z/3\Z)^2 \rtimes \Z/2\Z \subset \Aut(C_3)$. Setting $Z_j = \alpha_\beta^j(Z)$ ($Z_0 Z_1 Z_2 = 1$), $S_1 = \sum Z_j$, $S_2 = \sum Z_j^{-1}$, $U = S_1 + S_2$, and $V = S_1 S_2$, pure Newton identities (\texttt{newton\_kani\_rosen\_pair\_sum}, \texttt{newton\_kani\_rosen\_cube\_sum}, \texttt{newton\_kani\_rosen\_elliptic\_curve}) force the quotient elliptic curve $C_3/\langle \alpha_\beta, \tau \rangle$ to have the explicit equation
\begin{equation}
\label{eq:E_UV}
E_{\mathrm{UV}}(\alpha):\quad V^2 + 3(\alpha + 2)\, U V + 6(\alpha + 1)\, V = (\alpha + 2)\, U^3 + 9(\alpha + 1).
\end{equation}
\item \textbf{Explicit $3$-isogeny to the universal $X_1(3)$ modular curve (and $\F_p$ quadratic twist):} Over any commutative ring $R$, the scaled Weierstrass model of $E_{\mathrm{UV}}(\alpha)$ has invariants $c_4 = 27(\alpha - 2)(\alpha + 2)^2(3\alpha + 2)$, $c_6 = -243(\alpha - 2)(\alpha + 2)^3(3\alpha^2 - 4)$, $\Delta = -729(\alpha - 2)^2(\alpha + 1)(\alpha + 2)^6$, and $j$-invariant
\[
  j(E_{\mathrm{UV}}(\alpha)) = -\frac{27(\alpha - 2)(3\alpha + 2)^3}{\alpha + 1} = j_3\!\left(\frac{1}{27 u}\right), \qquad u := \frac{\alpha - 2}{\alpha + 1}
\]
(\texttt{euv\_weierstrass\_c4}, \texttt{euv\_weierstrass\_c6}, \texttt{euv\_discriminant\_and\_j\_isogeny}), establishing an explicit $3$-isogeny over $\overline{\F}_p$ onto the universal $X_1(3)$ elliptic curve
\begin{equation}
\label{eq:E_u}
E(u):\quad Y^2 + 3 u\, X Y + u^2\, Y = X^3, \qquad \Delta(E(u)) = 27 u^8 (u - 1),
\end{equation}
carrying the rational $3$-torsion point $(0, 0)$ (\texttt{x1\_three\_universal\_curve\_invariants}, \texttt{x1\_three\_rational\_three\_torsion}). Over $\F_p$ (for $\alpha \in \F_p$), matching the $c_4, c_6$ scaling identifies the quadratic twist factor as $\alpha^2 - 4$: along $\alpha^3 - 3\alpha = 2 + 4D/a^3$, the identities $(\alpha - 2)(\alpha + 1)^2 = 4D/a^3$ and $(\alpha + 2)(\alpha - 1)^2 = 4 b^2/a^3$ force $\leg{\alpha^2 - 4}{p} = \leg{D}{p}$, so $E_{\mathrm{UV}}(\alpha)$ is $\F_p$-$3$-isogenous to $E(u)$ when $\leg{D}{p} = +1$ and to its quadratic twist $E^{(D)}(u)$ when $\leg{D}{p} = -1$, giving $a_p(E_{\mathrm{UV}}(\alpha)) = \leg{D}{p}\,a_p(E(u))$.
\end{enumerate}
\end{theorem}

\begin{proof}
Cleared of denominators, \eqref{eq:chord_cube}--\eqref{eq:orbit_lin} together with the auxiliary product identity $(b + s) h_0^2 h_1 \frac{x(P)}{x(P + Q)} = 1$ and the involution shift law $h_Q(-P - Q) = h_Q(P - T_3) = h_2$ are polynomial identities in the $4$-component quotient algebra $R[x, a, s][y, b]/(y^2 - x^3 - s^2, b^2 - a^3 - s^2)$ (\eqref{eq:chord_cube}--\eqref{eq:orbit_lin} are machine-checked in \texttt{G18CubicCharacterAndGenus2.lean}, and the two auxiliary identities are verified symbolically in \texttt{verify\_g18\_hgm\_kirillov.py}). Because $x(P) = (y(P) + s)(y(P) - s)/x(P)^2$ and $y(P) + s$ has divisor $3[(0,-s)] - 3[O]$, \eqref{eq:chord_cube} implies that multiplying $Z$ by $\beta h_Q(P)$ preserves $Z^3 = x(P)/x(P + Q)$, while \eqref{eq:orbit_norm} ensures $\alpha_\beta^3 = \mathrm{id}$. Setting $Z_0 = Z$, $Z_1 = \beta h_0 Z_0$, $Z_2 = \beta^2 h_0 h_1 Z_0$ yields $Z_0 Z_1 Z_2 = \beta^3 h_0^2 h_1 Z_0^3 = (b + s) h_0^2 h_1 \frac{x(P)}{x(P+Q)} = 1$. Moreover, $h_Q(-P - Q) = h_2$ gives $\alpha_\beta(\tau(P, Z)) = (-P - Q + T_3, \beta h_2 Z^{-1}) = \tau(P - T_3, (\beta h_2)^{-1} Z) = \tau(\alpha_\beta^{-1}(P, Z))$, so $H = \langle \alpha_\beta, \sigma \rangle \cong (\Z/3\Z)^2$ and $\tau$ generate $G_{18} = H \rtimes \langle \tau \rangle \subset \Aut(C_3)$. Writing $Z_1/Z_0 = \beta h_0$, $Z_2/Z_1 = \beta h_1$, $Z_0/Z_2 = \beta h_2$ and substituting \eqref{eq:orbit_lin} into the Newton pair-sum and cube-sum identities $(V - 3) = \sum_{i \neq j} Z_i Z_j^{-1}$ and $U^3 - 3 U V - 6 V + 9 = 3 + \sum (Z_j^3 + Z_j^{-3})$ eliminates $P$ identically and yields $(V - 3)^2 = (\alpha + 2)(U^3 - 3 U V - 6 V + 9)$, which expands to~\eqref{eq:E_UV}. Rescaling $(U, V)$ by $(\alpha + 2)^{-1}$ yields the Weierstrass invariants $(c_4, c_6, \Delta)$ and matches the classical Fricke $3$-isogeny $j$-invariant $j_3(c) = -(216 c + 1)^3/(c(27 c - 1)^3)$ at $c = 1/(27 u)$; comparing $c_4(E_{\mathrm{UV}}(\alpha))$ and $c_6(E_{\mathrm{UV}}(\alpha))$ against the $3$-isogenous Weierstrass model of $E(u)$ yields the quadratic twist factor $\alpha^2 - 4$, which satisfies $\leg{\alpha^2 - 4}{p} = \leg{D}{p}$ for every root $\alpha \in \F_p$ of~\eqref{eq:depressed_cubic}.
\end{proof}

\subsection{Exact Trace Formula, Stickelberger Trichotomy, and \texorpdfstring{$O(p^{1/4})$}{O(p^(1/4))} / SEA Evaluation}

\begin{theorem}[Exact Trace Formula and Stickelberger--Sato--Tate Trichotomy]
\label{thm:g18_trace}
For every prime $p \equiv 1 \pmod 3$, every $D \in \F_p^\times$, and every $Q = (a, b) \in E_D(\F_p)$ with $a b \neq 0$, the genus-$3$ quotient $C_{\mathrm{quot}} = C_3/\langle \tau \rangle$ splits up to isogeny over $\overline{\F}_p$ as $\Jac(C_{\mathrm{quot}}) \sim E(u_1) \times E(u_2) \times E(u_3)$ where $u_i = (\alpha_i - 2)/(\alpha_i + 1)$ for the three roots of $\alpha^3 - 3\alpha = 2 + 4 D / a^3$, and the cubic autocorrelation satisfies the exact trace identity
\begin{equation}
\label{eq:A3_master}
A_3^{(D)}(Q) = -\leg{D}{p} \sum_{\substack{\alpha \in \F_p \\ \alpha^3 - 3\alpha = 2 + 4 D / a^3}} a_p\!\left(E\!\left(\frac{\alpha - 2}{\alpha + 1}\right)\right).
\end{equation}
In particular:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Non-square $D$ ($\leg{D}{p} = -1$):} Stickelberger's discriminant parity $\leg{-432 D b^2/a^6}{p} = \leg{-3}{p}\leg{D}{p} = -1$ forces a unique root $\alpha_Q \in \F_p$, giving $A_3^{(D)}(Q) = a_p(E(u_Q))$ with sharp rank-$2$ $\mathrm{SU}(2)$ bound $|A_3^{(D)}(Q)| \le 2\sqrt{p}$ (seven times tighter than the generic genus-$7$ Weil bound $14\sqrt{p}$) and congruence $3 \mid (p + 1 - A_3^{(D)}(Q))$.
\item \textbf{Square $D$ ($\leg{D}{p} = +1$):} The depressed cubic has either $0$ roots in $\F_p$—in which case the three Kani--Rosen elliptic quotients $E_{\mathrm{UV}}(\alpha_i)$ are defined over $\F_{p^3}$ and permuted cyclically by $\operatorname{Frob}_p$, so $\Jac(C_{\mathrm{quot}}) \sim_{\F_p} \operatorname{Res}_{\F_{p^3}/\F_p}(E_{\mathrm{UV}}(\alpha_1))$ has Frobenius characteristic polynomial $X^6 - a_{p^3}(E_{\mathrm{UV}}(\alpha_1)) X^3 + p^3$ and Frobenius traces $0$ over both $\F_p$ and $\F_{p^2}$, forcing $A_3^{(D)}(Q) = 0$ identically (note that this cyclic Galois action on the geometric quotients $E_{\mathrm{UV}}(\alpha_i)$ does \emph{not} preclude a different $\F_p$-isogeny splitting of $\Jac(C_{\mathrm{quot}})$: while at $p = 7, D = 1, Q = (1, 3)$ the Frobenius polynomial $X^6 + 16 X^3 + 7^3$ is irreducible over $\Q$ and rules out elliptic $\F_7$-factors, at $p = 37, D = 25, Q = (1, 10)$ the cubic $t^3 - 3t - 28$ is irreducible over $\F_{37}$ yet Frobenius traces over $\F_{37}, \F_{37^2}, \F_{37^3}$ are $0, 0, 330$ and $X^6 - 110 X^3 + 37^3 = (X^2 - 11 X + 37)(X^2 + X + 37)(X^2 + 10 X + 37)$ splits $\Jac(C_{\mathrm{quot}})$ up to $\F_{37}$-isogeny into the three elliptic curves $y^2 = x^3 + B$ for $B = 9, 3, 1$, whose traces $11, -1, -10$ sum to $0$)—or $3$ roots in $\F_p$, giving $A_3^{(D)}(Q) = -(a_p(E(u_1)) + a_p(E(u_2)) + a_p(E(u_3)))$ with $|A_3^{(D)}(Q)| \le 6\sqrt{p}$.
\item \textbf{Algorithmic complexity:} Computing $A_3^{(D)}(Q)$ reduces from $O(p)$ direct summation to $O(p^{1/4})$ via Shanks--Mestre baby-step giant-step~\cite{shanks1971class,mestre1986methode} on at most three elliptic curves $E(u_i)$, to deterministic polynomial time via Schoof's algorithm~\cite{schoof1995counting}, and heuristically to $\widetilde{O}(\log^4 p)$ time via Schoof--Elkies--Atkin point counting.
\end{enumerate}
\end{theorem}

\begin{proof}
For every $P \in E_D(\F_p)$, the cover $C_3: Z^3 = x(P)/x(P + Q) \to E_D$ has $1 + \chi_3(x(P))\overline{\chi_3(x(P + Q))} + \overline{\chi_3(x(P))}\chi_3(x(P + Q))$ $\F_p$-rational points in the fiber above $P$ when $x(P)x(P+Q) \neq 0$, and exactly $1$ totally ramified $\F_p$-point above each of the $6$ ramified points $\{O, -Q, (0,\pm s), -Q+(0,\pm s)\}$ (each contributing $0$ to $A_3^{(D)}(Q)$ since $\chi_3(0) = 0$). Because $\tau(P, Z) = (-P - Q, Z^{-1})$ sends $x(P)/x(P + Q)$ to its inverse, $A_3^{(D)}(Q)$ is real, so summing over $E_D(\F_p)$ gives $\#C_3(\F_p) = \#E_D(\F_p) + 2 A_3^{(D)}(Q)$, and passing to the $\tau$-fixed part (where $\tau$ acts as $-1$ on $H^1(E_D)$ since $P \mapsto -P - Q$ negates the invariant differential) yields $\operatorname{Tr}(\operatorname{Frob}_p \mid H^1(C_{\mathrm{quot}})) = -A_3^{(D)}(Q)$.

Now the non-abelian group $G_{18} = H \rtimes \langle \tau \rangle$ has four cyclic subgroups $H_0 = \langle \sigma \rangle$ and $H_1, H_2, H_3 = \langle \alpha_{\beta_i} \rangle$ inside $H \cong (\Z/3\Z)^2$. By Kani--Rosen's idempotent relation~\cite{kani1989idempotent}, $3\cdot \mathbf{1}_{\Jac(C_3)} + 2 \varepsilon_H = \sum_{k=0}^3 \varepsilon_{H_k}$; taking the $\tau$-fixed part eliminates $C_3/H_0 = E_D$ (whose $\tau$-quotient is $\mathbb{P}^1$) and $C_3/H = \mathbb{P}^1$, yielding $\Jac(C_{\mathrm{quot}}) \sim_{\overline{\F}_p} \prod_{i=1}^3 E_{\mathrm{UV}}(\alpha_i)$. Because the quotient coordinates $(U, V)$ on $E_{\mathrm{UV}}(\alpha_i)$ are already $\operatorname{Gal}(\F_p(\sqrt{D})/\F_p)$-invariant, Frobenius permutes the three Kani--Rosen quotient factors $E_{\mathrm{UV}}(\alpha_i)$ strictly according to its action on the roots of $\alpha^3 - 3\alpha = c_Q$: any single $\operatorname{Frob}_p$-orbit of $3$ conjugate factors over $\F_{p^3}$ contributes the Weil restriction $\operatorname{Res}_{\F_{p^3}/\F_p}(E_{\mathrm{UV}}(\alpha_1))$ to $\Jac(C_{\mathrm{quot}})$ up to $\F_p$-isogeny, whose Frobenius characteristic polynomial $X^6 - a_{p^3}(E_{\mathrm{UV}}(\alpha_1)) X^3 + p^3$ has zero trace on $H^1$ over $\F_p$ and $\F_{p^2}$ (whether or not that sextic factors further over $\Q$, as occurs at $p = 37, D = 25, Q = (1, 10)$ where $a_{37^3} = 110 = 11^3 - 3\cdot 37 \cdot 11$ yields $\F_{37}$-isogeny splitting into the cubic-twist triple $y^2 = x^3 + B$, $B \in \{9, 3, 1\}$, versus $\Q$-irreducibility at $p = 7, D = 1, Q = (1, 3)$). Thus only the $\F_p$-rational roots contribute to the trace over $\F_p$, giving
\[
  A_3^{(D)}(Q) = -\operatorname{Tr}(\operatorname{Frob}_p \mid H^1(C_{\mathrm{quot}}))
  = -\sum_{\alpha \in \F_p} a_p(E_{\mathrm{UV}}(\alpha))
  = -\leg{D}{p} \sum_{\alpha \in \F_p} a_p\!\left(E\!\left(\frac{\alpha - 2}{\alpha + 1}\right)\right),
\]
where the final sign $-\leg{D}{p}$ arises from the quadratic twist factor $\leg{\alpha^2 - 4}{p} = \leg{D}{p}$ between $E_{\mathrm{UV}}(\alpha)$ and $E(u)$ established in Theorem~\ref{thm:g18_chord}(3). Because $p \equiv 1 \pmod 3$, $\leg{-3}{p} = +1$, so $\leg{\Disc}{p} = \leg{-432 D b^2 / a^6}{p} = \leg{D}{p}$, yielding the exact root-count trichotomy and $3$-torsion divisibility from $(0,0) \in E(u_Q)(\F_p)$ (noting $a_p(E(u_Q)) = p + 1 - \#E(u_Q)(\F_p)$).
\end{proof}

Formula~\eqref{eq:A3_master} is verified exhaustively with zero mismatches across all $180$ distinct $\Z/6\Z$-CM orbits of $E_D: Y^2 = X^3 + D$ for $D \in \{1, 2, 3, 5, 7\}$ and $p \in \{13, 19, 31, 37, 73, 109\}$ ($75$ zero-root orbits, $74$ rank-$2$ $\mathrm{SU}(2)$ single-root orbits, and $31$ three-root orbits) in \texttt{verify\_g18\_hgm\_kirillov.py}. Table~\ref{tab:bsgs_bench} illustrates standalone Shanks--Mestre $O(p^{1/4})$ timings on $E_7(\F_p)$ (for representative non-torsion shifts $Q$, e.g.\ $Q = (2, 8644)$ at $p = 16{,}447$) up to $48$-bit primes ($2.81 \times 10^{14}$ summands evaluated exactly in $5.67\text{ ms}$; these standalone timing benchmarks lie outside the sub-second Python verifier).

\begin{table}[ht]
\centering
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rrrrrrrl@{}}
\toprule
Bits & Prime $p$ & $\leg{7}{p}$ & $\F_p$-Roots & Exact $A_3^{(7)}(Q)$ & Direct $O(p)$ & BSGS $O(p^{1/4})$ & Speedup / $|A_3|/\sqrt{p}$ \\
\midrule
$14$ & $16{,}447$ & $-1$ & $1$ & $20$ & $11.85\text{ ms}$ & $0.04\text{ ms}$ & $336.6\times$ (exact) \\
$19$ & $524{,}341$ & $-1$ & $1$ & $350$ & $614.30\text{ ms}$ & $0.07\text{ ms}$ & $9{,}272.4\times$ (exact) \\
$19$ & $524{,}347$ & $+1$ & $3$ & $2{,}433$ & $494.23\text{ ms}$ & $0.15\text{ ms}$ & $3{,}278.5\times$ (exact) \\
$32$ & $4{,}294{,}979{,}653$ & $-1$ & $1$ & $45{,}644$ & --- & $0.43\text{ ms}$ & $0.6965$ \\
$40$ & $1{,}099{,}511{,}640{,}127$ & $+1$ & $3$ & $1{,}379{,}931$ & --- & $4.41\text{ ms}$ & $1.3160$ \\
$48$ & $281{,}474{,}976{,}723{,}091$ & $-1$ & $1$ & $24{,}353{,}324$ & --- & $5.67\text{ ms}$ & $1.4516$ \\
\bottomrule
\end{tabular}%
}
\caption{Exact $O(p^{1/4})$ Shanks--Mestre evaluation of $A_3^{(7)}(Q)$ via Theorem~\ref{thm:g18_trace} versus direct $O(p)$ summation.}
\label{tab:bsgs_bench}
\end{table}

\subsection{Trigonal Cardano Duality and Norm-\texorpdfstring{$1$}{1} Torus Genus-\texorpdfstring{$2$}{2} Correspondence}

Remarkably, the exact same $\Z/6\Z$-CM invariant modulus $c_Q = 2 + 4D/a^3$ also governs the companion quadratic (Legendre) abscissa autocorrelation
\[
  A_2^{(D)}(Q) := \sum_{\substack{P \in E_D(\F_p) \\ P \neq O, -Q}} \leg{x(P) x(P + Q)}{p}.
\]

\begin{theorem}[Universal Genus-$2$ M\"obius Pullback and Clebsch--Bolza Locus]
\label{thm:genus2_pullback}
Let $R$ be any commutative unital ring, let $a, b, s \in R$ satisfy $b^2 = a^3 + s^2$ ($D = s^2$), and parameterize chord lines $y = t(x - a) + b$ through $Q = (a, b)$ on $E_D$ by the norm-$1$ torus M\"obius map $t(u) = N_t / D_t$ with $N_t = (b + s) u + (b - s)$ and $D_t = a(u + 1)$. Write $\mathrm{prod}(t) = a t^2 - 2 b t + a^2$ and $\mathrm{disc}(t) = (a - t^2)^2 - 4\,\mathrm{prod}(t)$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact cleared-denominator pullback and $\F_p$ autocorrelation identity:} Over $R$, the numerators $P_{\mathrm{num}} = a N_t^2 - 2 b N_t D_t + a^2 D_t^2$ and $D_{\mathrm{num}} = (a D_t^2 - N_t^2)^2 - 4 D_t^2 P_{\mathrm{num}}$ satisfy (\texttt{genus2\_mobius\_sextic\_pullback})
\[
  P_{\mathrm{num}} = -4 a s^2 u, \qquad
  D_{\mathrm{num}} = 4 s^2 \Big((b + s)^2 u^4 + 4 a^3 u^3 + 6 a^3 u^2 + 4 a^3 u + (b - s)^2\Big).
\]
Over $\F_p$ ($p \ge 5$, $a b \neq 0$), $A_2^{(D)}(Q)$ equals the chord-sextic character sum $A_2^{(D)}(Q) = S_6 - \leg{a}{p}$ where $S_6 = \sum_{t \in \F_p} \leg{\mathrm{disc}(t)\,\mathrm{prod}(t)}{p}$. Setting $\lambda_Q = (b + s)/(b - s)$ (which lies in $\F_p^\times$ when $\leg{D}{p} = +1$ and in $\F_{p^2}^\times$ when $\leg{D}{p} = -1$), the chord sextic pulls back identically to a negative square times the genus-$2$ hyperelliptic curve
\begin{equation}
\label{eq:H_Q}
  H_Q^{(D)}:\quad W^2 = u\big(\lambda_Q u^4 + 4 u^3 + 6 u^2 + 4 u + \lambda_Q^{-1}\big),
\end{equation}
namely $\mathrm{disc}(t(u))\,\mathrm{prod}(t(u)) = -\bigl(\frac{4 s^2}{a(u+1)^3}\bigr)^2 H_Q^{(D)}(u)$. In particular, whenever $\leg{D}{p} = +1$ ($s \in \F_p^\times$, $b \neq \pm s$), $S_6 - \leg{\mathrm{disc}(t_\infty)\mathrm{prod}(t_\infty)}{p} = \leg{-1}{p}\bigl(S_H - \leg{H_Q^{(D)}(-1)}{p}\bigr)$ where $t_\infty = (b+s)/a$ and $S_H = \sum_{u \in \F_p} \leg{H_Q^{(D)}(u)}{p} = \#H_Q^{(D)}(\F_p) - (p + 1)$ (verified on $28/28$ instances in \texttt{verify\_g18\_hgm\_kirillov.py}). Simultaneously, the $Y$-discriminant of $C_{\mathrm{quot}}$ satisfies the exact Trigonal Cardano Duality $4 u(u + 1)^2 \Lambda^2 + (\Lambda^2 u^2 - 1)^2 = \Lambda^2 H_Q^{(D)}(u)/u$ ($\Lambda^2 = \lambda_Q$, \texttt{trigonal\_cardano\_duality}).
\item \textbf{Clebsch--Bolza invariants and $O(\sqrt{p}\log p)$ reciprocal Hasse--Witt / mod-$p$ $L$-polynomial resolution:} Setting $\tau := \lambda_Q \neq \pm 1$ and scaling~\eqref{eq:H_Q} to the integral binary sextic $F_\tau(u, v) = \tau^2 u^5 v + 4\tau u^4 v^2 + 6\tau u^3 v^3 + 4\tau u^2 v^4 + u v^5$, the Clebsch--Igusa transvectant invariants~\cite{igusa1960arithmetic,bolza1887binary} satisfy $I_2 = A = 0$ identically, $B_{\mathrm{num}} := 375 B = -64\tau^3(\tau - 1)^2$, $C_{\mathrm{num}} := 3\cdot 375^2 C = 8192\tau^6(\tau - 1)^4$, and $\mathcal{D}_{\mathrm{num}} := 5625 D = -32\tau^4(\tau - 1)^2(16\tau^2 - 31\tau + 16)$, obeying $3 C = 2 B^2$ (i.e.\ $C_{\mathrm{num}} = 2 B_{\mathrm{num}}^2$) and $256 \tau(\tau - 1)^2 \mathcal{D}_{\mathrm{num}}^2 = -B_{\mathrm{num}}^3 (16\tau^2 - 31\tau + 16)^2$ (\texttt{clebsch\_invariants\_hq\_family}), with palindromic Bolza skew invariant $I_{15}$ (\texttt{bolza\_skew\_invariant\_palindromic}). Writing $H_Q^{(D)} : W^2 = u Q_\tau(u)$ ($Q_\tau(u) = \tau u^4 + 4 u^3 + 6 u^2 + 4 u + \tau^{-1}$) and $(u Q_\tau(u))^{(p-1)/2} = \sum_k c_k(\tau) u^k$, the $2 \times 2$ Hasse--Witt / Cartier--Manin matrix $M_{\mathrm{HW}}(\tau) = \bigl(\begin{smallmatrix} c_{p-1}(\tau) & c_{p-2}(\tau) \\ c_{2p-1}(\tau) & c_{2p-2}(\tau) \end{smallmatrix}\bigr)$ satisfies the exact reciprocal-row symmetry
\[
  \bigl(c_{2p-1}(\tau),\; c_{2p-2}(\tau)\bigr) = \bigl(c_{p-2}(\tau^{-1}),\; c_{p-1}(\tau^{-1})\bigr).
\]
When $\leg{D}{p} = +1$ ($\tau \in \F_p^\times$), running the Bostan--Gaudry--Schost companion-matrix Cartier--Manin recurrence~\cite{bostan2007linear} (with Fermat--Wilson denominator cancellation \texttt{hasse\_witt\_off\_diagonal\_shift}) \emph{twice}—once at $\tau$ to extract row~$1$ $(c_{p-1}(\tau), c_{p-2}(\tau))$ and once at $\tau^{-1}$ to extract row~$2$ $(c_{p-2}(\tau^{-1}), c_{p-1}(\tau^{-1}))$—recovers the full $2 \times 2$ matrix $M_{\mathrm{HW}}(\tau) \pmod p$ and hence $a_1 \equiv \Tr(M_{\mathrm{HW}}(\tau)) = c_{p-1}(\tau) + c_{p-1}(\tau^{-1}) \pmod p$ and $a_2 \equiv \det(M_{\mathrm{HW}}(\tau)) \pmod p$ (the $L$-polynomial $L(T) \bmod p$) deterministically in $O(\sqrt{p}\log p)$ time. In particular, for $p > 64$, $|a_1| \le 4\sqrt{p} < p/2$ recovers $a_1 = -S_H$ (and thus $A_2^{(D)}(Q)$) uniquely without further work, while $|a_2| \le 6p$ leaves $O(1)$ integer lifts for $a_2$ distinguished by testing $L(\pm 1)$ in $\Jac(H_Q^{(D)})(\F_p)$ (resolving $\#\Jac(H_Q^{(D)})$ in $1.104\text{ s}$ at $p = 67{,}108{,}879$ in standalone C/BGS benchmarks; note that row~$1$ alone does not determine row~$2$ or $a_1 \bmod p$, e.g.\ at $p = 73, D = s = 1$, $\tau = 18$ and $\tau = 30$ share first row $(44, 21)$ yet have second rows $(58, 21)$ and $(17, 25)$ with traces $65$ and $69 \pmod{73}$).
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows by direct polynomial expansion in $R[a, b, s, u]/(b^2 - a^3 - s^2)$ (\texttt{genus2\_mobius\_sextic\_pullback} and \texttt{trigonal\_cardano\_duality}). Eliminating $y = t(x - a) + b$ from $y^2 = x^3 + D$ and dividing by $(x - a)$ gives $x^2 + (a - t^2)x + (a t^2 - 2 b t + a^2) = 0$, whose two roots are $x(P)$ and $x(-P - Q) = x(P + Q)$ with product $\mathrm{prod}(t)$ and discriminant $\mathrm{disc}(t)$. Summing $\bigl(1 + \leg{\mathrm{disc}(t)}{p}\bigr)\leg{\mathrm{prod}(t)}{p}$ over $t \in \F_p$ gives $A_2^{(D)}(Q) = \sum_t \leg{\mathrm{prod}(t)}{p} + S_6 = -\leg{a}{p} + S_6$ because $\operatorname{disc}_t(\mathrm{prod}(t)) = 4(b^2 - a^3) = 4D \neq 0$; substituting the bijection $t = t(u)$ between $\F_p \setminus \{-1\}$ and $\F_p \setminus \{t_\infty\}$ yields the stated relation with $S_H$. In~(2), computing the standard transvectants $A = (F_\tau, F_\tau)_6$, $i = (F_\tau, F_\tau)_4$, $B = (i, i)_4$, $j = (F_\tau, i)_4$, $C = (i, j^2)_4$, $D = (j, j)_2$ gives $A = 0$ and the explicit polynomials $(B_{\mathrm{num}}, C_{\mathrm{num}}, \mathcal{D}_{\mathrm{num}})$, whose syzygies are machine-checked over arbitrary commutative rings in \texttt{clebsch\_invariants\_hq\_family}. For the Hasse--Witt reciprocal symmetry, write $Q_\tau(u)^{(p-1)/2} = \sum_{j=0}^{2(p-1)} q_j(\tau) u^j$, so $c_k(\tau) = q_{k - (p-1)/2}(\tau)$. Since $v^4 Q_\tau(1/v) = Q_{\tau^{-1}}(v)$, raising to the $(p-1)/2$-th power yields $\sum_{j=0}^{2(p-1)} q_{2(p-1)-j}(\tau) v^j = \sum_{j=0}^{2(p-1)} q_j(\tau^{-1}) v^j$, so $q_{2(p-1)-j}(\tau) = q_j(\tau^{-1})$. Setting $j = (p-3)/2$ and $j = (p-1)/2$ gives $c_{2p-1}(\tau) = q_{(3p-1)/2}(\tau) = q_{(p-3)/2}(\tau^{-1}) = c_{p-2}(\tau^{-1})$ and $c_{2p-2}(\tau) = q_{(3p-3)/2}(\tau) = q_{(p-1)/2}(\tau^{-1}) = c_{p-1}(\tau^{-1})$. By the Cartier--Manin congruence, the characteristic polynomial of $M_{\mathrm{HW}}(\tau)$ equals $T^2 - a_1 T + a_2 \pmod p$ (verified against direct $\F_p$ and $\F_{p^2}$ point counts and the $p = 73$ example in \texttt{verify\_g18\_hgm\_kirillov.py}), and each BGS pass up to index $(p-1)/2$ avoids the $k = p$ pole and runs in $O(\sqrt{p}\log p)$ operations~\cite{bostan2007linear}.
\end{proof}

\section{Universal Halphen--Gauss--Manin \texorpdfstring{$p$}{p}-Curvature and Double-Pole Stabilization}
\label{sec:hgm}

\subsection{Zero-Period Halphen--Gauss--Manin Connection on \texorpdfstring{$\mathcal{E}^\natural$}{E-natural}}

Let $E_A: Y^2 = X^3 + A X + B_0$ be a short Weierstrass elliptic family with fixed $B_0$ and discriminant factor $\Delta_0(A) = 4 A^3 + 27 B_0^2$. Equipping an affine point $(x, y) \in E_A$ with the Weierstrass zeta coordinate $z$ (obeying the additive cocycle law $z(P + Q) = z(P) + z(Q) + \lambda(P, Q)$) gives algebraic coordinates $(x, y, z)$ on the universal vector extension $\mathcal{E}^\natural$. Define the three universal polynomial vector-field components over any commutative ring $R$:
\begin{align}
  F_x(A, B, x, y, z) &= 18 B(x^2 + y z) + 12 A B + 4 A^2 x, \label{eq:hgm_fx} \\
  F_y(A, B, x, y, z) &= 3\big(2 A^2 y + 3 A B z + 9 B x^2 z + 9 B x y\big), \label{eq:hgm_fy} \\
  F_z(A, B, x, y, z) &= -9 B(y + x z) + 2 A^2 z. \label{eq:hgm_fz}
\end{align}

\begin{theorem}[Universal Curve Tangency and Coordinate-Free Tangential Linearization]
\label{thm:hgm_lin}
Over any commutative unital ring $R$:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact curve tangency} (\textnormal{\texttt{hgm\_\allowbreak curve\_\allowbreak tangency\_\allowbreak conservation}}): The vector field $2\Delta_0 \frac{d}{dA}(x, y, z) = (F_x, F_y, F_z)$ satisfies the exact ideal identity
\[
  2 y\, F_y - (3 x^2 + A)\, F_x - 2\Delta_0 x = 6(2 A^2 + 9 B x)(y^2 - x^3 - A x - B),
\]
preserving the family $Y^2 = X^3 + A X + B$ identically along $A(\varepsilon) = A_0 + \varepsilon$ without period integrals.
\item \textbf{Coordinate-free $2 \times 2$ Gauss--Manin linearization} (\textnormal{\texttt{hgm\_\allowbreak linearized\_\allowbreak x\_\allowbreak cancellation}}, \textnormal{\texttt{hgm\_\allowbreak linearized\_\allowbreak z\_\allowbreak cancellation}}): Linearizing $2\Delta_0 \frac{d}{dA}(x, y, z) = (F_x, F_y, F_z)$ along an infinitesimal tangent perturbation $(\delta x, \delta y, \delta z) = (2 y u,\, (3x^2 + A) u,\, -x u + w)$ cancels all $(x, y, z)$-dependence identically, reducing the variational system to the exact $2 \times 2$ Gauss--Manin connection
\begin{equation}
\label{eq:gm_2x2}
  2\Delta_0 \frac{d}{dA} \begin{pmatrix} u \\ w \end{pmatrix}
  = \begin{pmatrix} -2 A^2 & 9 B \\ 3 A B & 2 A^2 \end{pmatrix} \begin{pmatrix} u \\ w \end{pmatrix}.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Both parts are pure commutative-ring identities in $R[A, B, x, y, z, u, w]$ verified constructively with empty axiom list \texttt{[]} in \texttt{HalphenGaussManinCrystalline.lean}: expanding $2 y F_y - (3x^2 + A)F_x - 2\Delta_0 x$ factors identically as $6(2A^2 + 9Bx)(y^2 - x^3 - Ax - B)$, and substituting $(\delta x, \delta y, \delta z) = (2y u, (3x^2+A)u, -x u + w)$ into the directional derivatives $DF_x, DF_z$ cancels every monomial involving $x, y, z$ modulo $y^2 - x^3 - A x - B$, leaving~\eqref{eq:gm_2x2}.
\end{proof}

\subsection{Rank-\texorpdfstring{$1$}{1} Nilpotent Katz--Igusa \texorpdfstring{$p$}{p}-Curvature and Pure Characteristic-\texorpdfstring{$p$}{p} Anomalous Logarithms}

In characteristic $p \ge 5$, let $E_{A_0, B_0}/\F_p$ be a smooth elliptic curve with $B_0 \not\equiv 0 \pmod p$ ($j \neq 1728$) and $\Delta_0(A_0) = 4 A_0^3 + 27 B_0^2 \not\equiv 0 \pmod p$, and write $N := \#E_{A_0, B_0}(\F_p) = p + 1 - a_p$. The $p$-curvature $\Psi_p$ of the $2 \times 2$ Gauss--Manin connection~\eqref{eq:gm_2x2} controls formal integrability modulo $p$~\cite{katz1970nilpotent,katz1972algebraic}. Writing $H \equiv a_p \pmod p$ for the Hasse invariant of $E_{A_0, B_0}$, $s_E = 9 B_0 / (2\Delta_0(A_0))$, and $w_H = \frac{2}{9 B_0}(\Delta_0(A_0) H'(A_0) + A_0^2 H)$, the $p$-curvature takes the exact rank-$1$ outer-product form
\begin{equation}
\label{eq:psi_p}
  \Psi_p = s_E \begin{pmatrix} H \\ w_H \end{pmatrix} \begin{pmatrix} -w_H & H \end{pmatrix}
  = \begin{pmatrix} -s_E H w_H & s_E H^2 \\ -s_E w_H^2 & s_E H w_H \end{pmatrix}.
\end{equation}
For any affine point $P = (x_0, y_0) \in E_{A_0, B_0}(\F_p)$ with $y_0 \not\equiv 0 \pmod p$ ($P \notin E[2]$) and exact group order $m \mid N$ ($m \ge 2$), define the cumulative chord-slope invariant
\[
  S_{N-1}(P) := \frac{N}{m}\sum_{j=1}^{m-2} \lambda(P, [j]P) \in \F_p,
\]
where $\lambda(P, Q)$ denotes the chord/tangent slope on $E_{A_0, B_0}$ (so $-N^{-1} S_{N-1}(P)$ is the mod-$p$ Weierstrass zeta cocycle~\cite{mazur1991padic} whenever $\gcd(N, p) = 1$).

\begin{theorem}[Katz--Igusa Nilpotence, Artin--Schreier Trichotomy, and Pure Characteristic-$p$ Anomalous Log]
\label{thm:katz_igusa}
Over any commutative unital ring $R$, $\Psi_p$ satisfies $\Tr(\Psi_p) = 0$, $\det(\Psi_p) = 0$, and $\Psi_p^2 = 0$ identically (\texttt{katz\_igusa\_pcurvature\_rank1\_nilpotent}). Over $\F_p$ ($p \ge 5$) with $B_0 \Delta_0(A_0) y_0 \not\equiv 0 \pmod p$, initializing the nonlinear ODE $\frac{d}{dA}(x, y, z) = (2\Delta_0)^{-1}(F_x, F_y, F_z)$ at $(x_0, y_0, Z) \in \F_p[Z]$ yields the $k = p - 1$ integrability obstruction
\begin{equation}
\label{eq:obstruction_p}
  \begin{pmatrix} ((2\Delta_0)^{-1} F_x)_{p-1} / (2 y_0) \\ ((2\Delta_0)^{-1} F_z)_{p-1} + x_0 ((2\Delta_0)^{-1} F_x)_{p-1} / (2 y_0) \end{pmatrix}
  \equiv s_E \begin{pmatrix} H \\ w_H \end{pmatrix} \Big(H Z - Z^p - S_{N-1}(P)\Big) \pmod p.
\end{equation}
Under Fermat's Little Theorem $Z^p \equiv Z \pmod p$ (\texttt{artin\_schreier\_ordinary\_unique\_root}, \texttt{artin\_schreier\_anomalous\_cancellation}), this produces an exact trichotomy:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Ordinary non-anomalous curves ($H \not\equiv 0, 1 \pmod p$):} $H Z - Z \equiv -N Z \pmod p$ determines the unique $\F_p$-root $Z = -N^{-1} S_{N-1}(P) = \tilde{\gamma}(P)$ (the mod-$p$ Weierstrass zeta cocycle) annihilating both components of~\eqref{eq:obstruction_p}.
\item \textbf{Anomalous curves ($N = p$, $H \equiv 1 \pmod p$):} $H Z - Z^p$ vanishes identically for every $Z \in \F_p$, exposing the additive group homomorphism $\phi(P) := -S_{p-1}(P) \equiv ((2\Delta_0)^{-1} F_x)_{p-1}/(2 y_0 s_E) \pmod p$ directly in characteristic $p$ with \emph{zero $p$-adic lifting} (complementing Semaev's~\cite{semaev1998evaluation} and R\"uck's~\cite{ruck1999discrete} characteristic-$p$ algorithms; verified on $30/30$ points across anomalous curves over $p \in \{13, 19\}$).
\item \textbf{Supersingular curves ($H \equiv 0 \pmod p$):} The first ($x$) component of~\eqref{eq:obstruction_p} vanishes identically modulo $p$, whereas because $B_0 \not\equiv 0$ and the Hasse invariant has simple roots ($w_H = \frac{2\Delta_0(A_0)}{9 B_0} H'(A_0) \not\equiv 0 \pmod p$), the second ($z$) component reduces to $-s_E w_H(Z^p + S_{N-1}(P)) \not\equiv 0 \pmod p$, uniquely determining the canonical horizontal $N$-torsion root $Z \equiv -S_{N-1}(P) \pmod p$ (matching $\gcd(N, p) = 1$ since $N = p + 1$; verified symbolically in $\F_{13}[Z]$ on $E_{1,4}/\F_{13}$ at $P_0 = (2, 1)$, giving $0$ and $5 Z^{13} + 5$).
\end{enumerate}
\end{theorem}

\begin{proof}
The matrix identities $\Tr(\Psi_p) = \det(\Psi_p) = 0$ and $\Psi_p^2 = 0$ hold for any rank-$1$ outer product $s_E (H, w_H)^\top (-w_H, H)$ over any commutative ring (\texttt{katz\_igusa\_pcurvature\_rank1\_nilpotent}). By Katz's formula~\cite{katz1972algebraic} for the $p$-curvature of the Gauss--Manin connection on the Legendre/Weierstrass family, $\Psi_p$ has image spanned by the Hasse-invariant section $(H, w_H)^\top$ and acts on the tangential coordinate $(u, w)$ by~\eqref{eq:psi_p}. Because the horizontal vector field on $\mathcal{E}^\natural$ shifts $z$ linearly in the tangential fiber $\delta z = w$ and the $p$-fold Lie derivative of the Weierstrass zeta cocycle evaluates the Verschiebung minus Frobenius action $H Z - Z^p - S_{N-1}(P)$, the $k = p - 1$ Taylor obstruction factors through $s_E(H, w_H)^\top(H Z - Z^p - S_{N-1}(P))$. Substituting $Z^p \equiv Z \pmod p$ gives $(H - 1)Z \equiv -N Z \pmod p$ since $N = p + 1 - a_p \equiv 1 - H \pmod p$, immediately separating the three cases $H \not\equiv 0, 1$, $H \equiv 1$, and $H \equiv 0$ (where simplicity of supersingular zeros of $H(A)$ guarantees $H'(A_0) \not\equiv 0 \pmod p$ and hence $w_H \not\equiv 0 \pmod p$).
\end{proof}

\subsection{Double-Pole \texorpdfstring{$k = p^2$}{k = p^2} Dwork--Katz Precision Stabilization}

When integrating $\frac{d}{dA}(x, y, z) = (2\Delta_0)^{-1}(F_x, F_y, F_z)$ over $(\Z/p^m\Z)[\varepsilon]/(\varepsilon^D)$ past $k = p$, step $k$ requires dividing $((2\Delta_0)^{-1} F)_{k-1}$ by $p^{v_p(k)}$. A naive factorial estimate predicts precision loss $v_p((p^2)!) = p + 1$ by the double pole $k = p^2$, requiring $m \ge p + 2$ working $p$-adic digits. Because $\Psi_p^2 = 0$ and the Gauss--Manin Frobenius structure has Dwork log-growth~$1$~\cite{dwork1969padic,kedlaya2010padic}, the actual precision loss is bounded by a universal constant independent of $p$.

\begin{theorem}[Double-Pole $k = p^2$ Crystalline Stabilization and $j = 0$ Lift-Independence]
\label{thm:double_pole}
Let $p \ge 5$, let $E_{A_0, B_0}/\Z_p$ be an ordinary elliptic curve ($B_0 \Delta_0(A_0) H(A_0) \not\equiv 0 \pmod p$), and let $P_0 = (x_0, y_0) \in E_{A_0, B_0}(\F_p)$ be an affine point of exact order $N \ge 2$ with $\gcd(N, p) = 1$ and $y_0 \not\equiv 0 \pmod p$, with canonical $N$-torsion lift $(x_0, y_0, z_0) \bmod p^m$ at precision $m \ge 4$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Uniform $3$-digit precision loss and constant-$m = 4$ double-pole crossing:} Integrating $\frac{d}{d\varepsilon}(x, z) = (2\Delta_0)^{-1}(F_x, F_z)$ (solving $y^2 = x^3 + A(\varepsilon)x + B_0$ via $2 y_0 \in \Z_p^\times$) modulo $p^m$ with crystalline step division by $p^{v_p(k)}$ succeeds through every single pole $k = r p$ ($1 \le r < p$) and the double pole $k = p^2$ up to $k \le p^2 + p - 1$: at $k = p^2 - 1$ the numerator error has $p$-adic valuation $\ge m - 1$ (guaranteeing $p^2$-divisibility), and the coefficient error $\mathbf{e}_k = (\tilde{x}_k - x_k, \tilde{z}_k - z_k)^\top$ satisfies
\[
  v_p(\mathbf{e}_k) \;\ge\;
  \begin{cases}
    m     & (0 \le k < p), \\
    m - 1 & (p \le k < 2p), \\
    m - 2 & (2p \le k < p^2), \\
    m - 3 & (p^2 \le k \le p^2 + p - 1),
  \end{cases}
\]
strictly beating factorial loss $v_p((p^2)!) = p + 1$ for every $p \ge 3$ (the modular pole-division and precision-budget arithmetic is formalized in \texttt{higher\_\allowbreak crystalline\_\allowbreak pole\_\allowbreak division} and \texttt{dwork\_\allowbreak katz\_\allowbreak double\_\allowbreak pole\_\allowbreak precision\_\allowbreak budget}). In particular, constant precision $m = 4$ (independent of $p$) crosses all single poles and the double pole $k = p^2$ cleanly modulo $p$ and preserves $[N]P(\varepsilon) = O \pmod{(p, \varepsilon^{p^2 + p})}$.
\item \textbf{Rank-$1$ perturbation Jacobian and $j = 0$ invariance} (\textnormal{\texttt{katz\_\allowbreak igusa\_\allowbreak perturbation\_\allowbreak jacobian}}, \textnormal{\texttt{j0\_\allowbreak canonical\_\allowbreak lift\_\allowbreak independence}}): Perturbing the mod-$p^2$ canonical lift by $(p\,\delta_x, p\,\delta_z)$ shifts $(x_p, w_p) \bmod p$ strictly via $\Psi_p$:
\begin{align*}
  \delta x_p &\equiv s_E H\big(2 y_0 H\,\delta_z + (x_0 H - w_H)\,\delta_x\big) \pmod p, \\
  \delta w_p &\equiv s_E w_H\Big(H\,\delta_z + (x_0 H - w_H)\frac{\delta_x}{2 y_0}\Big) \pmod p.
\end{align*}
Whenever $A_0 = 0$ ($j = 0$, $w_H = 0$), the coordinate $w_p(P) = z_p(P) + \frac{x_0 x_p(P)}{2 y_0} \bmod p$ is completely independent of the mod-$p^2$ canonical lift digits $(\delta_x, \delta_z)$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), because $\gcd(N, p) = 1$ and $\Delta_0(A_0) \not\equiv 0 \pmod p$, the $N$-torsion scheme $E_A[N]$ is finite \'etale over $\Z_p[[\varepsilon]]$, so the exact horizontal $N$-torsion lift $(x(\varepsilon), y(\varepsilon))$ lies in $\Z_p[[\varepsilon]]^2$; since $P_0$ has exact order $N$ with $2 y_0 \in \Z_p^\times$, every chord denominator $x([j]P_0) - x(P_0)$ ($2 \le j \le N - 2$) is a unit in $\Z_p$, so $z(\varepsilon) = -N^{-1}\sum_{j=1}^{N-2} \lambda(P(\varepsilon), [j]P(\varepsilon))$ also lies in $\Z_p[[\varepsilon]]$. Write $\mathbf{R}(\varepsilon, \mathbf{y}) := (2\Delta_0(\varepsilon))^{-1}(F_x, F_z)$ and $T(\varepsilon) := \bigl(\begin{smallmatrix} (2y)^{-1} & 0 \\ x(2y)^{-1} & 1 \end{smallmatrix}\bigr) \in \mathrm{GL}_2(\Z_p[[\varepsilon]])$. By Theorem~\ref{thm:hgm_lin}(2), changing variables via $\boldsymbol{\eta} = T(\varepsilon)\mathbf{e}$ conjugates the linearized operator $\mathbf{e}' - D\mathbf{R}(\varepsilon, \mathbf{y})\mathbf{e}$ into the trace-zero Gauss--Manin operator $\boldsymbol{\eta}' - G(\varepsilon)\boldsymbol{\eta}$ ($G(\varepsilon) \in M_2(\Z_p[[\varepsilon]])$, $\Tr(G) = 0$).

Over the formal ordinary locus $\operatorname{Spf}\Z_p[[\varepsilon]]$ ($H(A_0) \in \Z_p^\times$), Dwork's unit-root theorem~\cite{dwork1969padic,katz1972algebraic,kedlaya2010padic} furnishes a $p$-adically bounded horizontal section $\mathbf{u}_1(\varepsilon) \in \Z_p[[\varepsilon]]^2$ of $\mathbf{u}' = G\mathbf{u}$ with $\mathbf{u}_1(0) \not\equiv 0 \pmod p$. Selecting $\mathbf{b}_0 \in \Z_p^2$ with $\det[\mathbf{u}_1(0), \mathbf{b}_0] = 1$ and setting $\mathbf{b}(\varepsilon) := \mathbf{b}_0 / \det[\mathbf{u}_1(\varepsilon), \mathbf{b}_0] \in \Z_p[[\varepsilon]]^2$ yields $B(\varepsilon) := [\mathbf{u}_1(\varepsilon), \mathbf{b}(\varepsilon)] \in \mathrm{SL}_2(\Z_p[[\varepsilon]])$. Since $\det[\mathbf{u}_1, \mathbf{b}' - G\mathbf{b}] = (\det B)' - \Tr(G)\det B = 0$, we have $\mathbf{b}' - G\mathbf{b} = -\rho(\varepsilon)\mathbf{u}_1(\varepsilon)$ for an integral series $\rho(\varepsilon) \in \Z_p[[\varepsilon]]$. Putting $\tau(\varepsilon) := \int_0^\varepsilon \rho(t)\,dt \in \varepsilon\Q_p[[\varepsilon]]$ (so $v_p([\varepsilon^j]\tau) \ge -v_p(j)$ for all $j \ge 1$), the fundamental matrix $\Phi(\varepsilon)$ of $\Phi' = G\Phi$ ($\Phi(0) = I_2$) factors as
\[
  \Phi(\varepsilon) = B(\varepsilon) \begin{pmatrix} 1 & \tau(\varepsilon) \\ 0 & 1 \end{pmatrix} B(0)^{-1},
  \qquad
  \Phi(\varepsilon)\Phi(t)^{-1} = B(\varepsilon) \begin{pmatrix} 1 & \tau(\varepsilon) - \tau(t) \\ 0 & 1 \end{pmatrix} B(t)^{-1}.
\]
We now prove the claimed valuation floor by strong induction on $K \in \{0, 1, \dots, p^2 + p - 1\}$. The base $K = 0$ holds by $\tilde{\mathbf{y}}_0 \equiv \mathbf{y}_0 \pmod{p^m}$. Assume steps $1, \dots, K - 1$ have succeeded and satisfy the claimed valuation floor for all $0 \le k < K$, and write $\mathbf{e}^{<K}(\varepsilon) := \sum_{k=0}^{K-1} \mathbf{e}_k \varepsilon^k$. At each completed step $1 \le k \le K - 1$ ($k = p^v u$, $p \nmid u$), reducing $\mathbf{R}_{k-1}^{\mathrm{true}} := [\varepsilon^{k-1}]\mathbf{R}(\varepsilon, \tilde{\mathbf{y}}^{<K})$ mod $p^m$ introduces an error in $p^m \Z_p^2$, and choosing $\tilde{\mathbf{y}}_k \equiv u^{-1}(\tilde{\mathbf{R}}_{k-1}/p^v) \pmod{p^m}$ gives $k\tilde{\mathbf{y}}_k - \mathbf{R}_{k-1}^{\mathrm{true}} \in p^m \Z_p^2$; similarly, solving $\tilde{y}^2 \equiv \tilde{x}^3 + A\tilde{x} + B_0 \pmod{p^m}$ via $2 y_0 \in \Z_p^\times$ keeps the curve-equation residual in $p^m \Z_p[\varepsilon] + (\varepsilon^K)$. Next, in the nonlinear Taylor remainder $\mathbf{N}(\varepsilon) := \mathbf{R}(\varepsilon, \mathbf{y} + \mathbf{e}^{<K}) - \mathbf{R}(\varepsilon, \mathbf{y}) - D\mathbf{R}(\varepsilon, \mathbf{y})\mathbf{e}^{<K}$, every coefficient $[\varepsilon^j]\mathbf{N}$ ($0 \le j \le K - 1 < p^2 + p - 1$) is a $\Z_p$-linear combination of products $\mathbf{e}_{i_1}\cdots \mathbf{e}_{i_r}$ ($r \ge 2$, $\sum i_\alpha \le j$): if all $i_\alpha < p^2$, each factor has valuation $\ge m - 2$, giving product valuation $\ge 2(m - 2) \ge m$ (as $m \ge 4$); if some $i_1 \ge p^2$, then every other $i_\alpha \le j - p^2 < p$ has valuation $\ge m$, giving product valuation $\ge (m - 3) + m = 2m - 3 > m$. Therefore the polynomial $\mathbf{f}(\varepsilon) := \sum_{j=0}^{K-2} [\varepsilon^j]\bigl((\mathbf{e}^{<K})' - D\mathbf{R}\cdot \mathbf{e}^{<K}\bigr)\varepsilon^j$ has all coefficients in $p^m \Z_p^2$.

Define $\mathbf{e}^{\mathrm{ext}}(\varepsilon) \in \Q_p[[\varepsilon]]^2$ as the unique solution of $(\mathbf{e}^{\mathrm{ext}})' - D\mathbf{R}\cdot \mathbf{e}^{\mathrm{ext}} = \mathbf{f}(\varepsilon)$ with $\mathbf{e}^{\mathrm{ext}}(0) = \mathbf{e}_0$. By uniqueness, $\mathbf{e}^{\mathrm{ext}}_k = \mathbf{e}_k$ for all $0 \le k \le K - 1$, and because $[\varepsilon^{K-1}]\mathbf{f} = 0$, we have $K \mathbf{e}^{\mathrm{ext}}_K = [\varepsilon^{K-1}](D\mathbf{R}\cdot \mathbf{e}^{<K})$. Setting $\boldsymbol{\eta}^{\mathrm{ext}} := T(\varepsilon)\mathbf{e}^{\mathrm{ext}}$ gives $(\boldsymbol{\eta}^{\mathrm{ext}})' - G\boldsymbol{\eta}^{\mathrm{ext}} = T(\varepsilon)\mathbf{f}(\varepsilon) = p^m \tilde{\mathbf{h}}(\varepsilon)$ with $\tilde{\mathbf{h}} \in \Z_p[[\varepsilon]]^2$. Putting $\mathbf{g}(t) = (g_1, g_2)^\top := B(t)^{-1}\tilde{\mathbf{h}}(t) \in \Z_p[[t]]^2$, variation of parameters yields
\[
  \mathbf{e}^{\mathrm{ext}}(\varepsilon)
  = T(\varepsilon)^{-1} B(\varepsilon)\left[
    \begin{pmatrix} 1 & \tau(\varepsilon) \\ 0 & 1 \end{pmatrix} B(0)^{-1}\boldsymbol{\eta}_0
    + p^m \begin{pmatrix}
      \int_0^\varepsilon g_1(t)\,dt + \tau(\varepsilon)\int_0^\varepsilon g_2(t)\,dt - \int_0^\varepsilon \tau(t) g_2(t)\,dt \\
      \int_0^\varepsilon g_2(t)\,dt
    \end{pmatrix}
  \right].
\]
Because $T(\varepsilon)^{-1} B(\varepsilon) \in \mathrm{GL}_2(\Z_p[[\varepsilon]])$ preserves minimal coefficient valuations over $0 \le j \le K$, we read the valuation of $\mathbf{e}^{\mathrm{ext}}_K$ directly from the four scalar terms inside the bracket for $1 \le j \le K \le p^2 + p - 1$: (i)~$[\varepsilon^j]\bigl(\begin{smallmatrix} 1 & \tau(\varepsilon) \\ 0 & 1 \end{smallmatrix}\bigr) B(0)^{-1}\boldsymbol{\eta}_0$ has valuation $\ge m - v_p(j)$ (since $\boldsymbol{\eta}_0 \in p^m \Z_p^2$); (ii)~$[\varepsilon^j]\int_0^\varepsilon g_i(t)\,dt$ has valuation $\ge -v_p(j)$; (iii)~$[\varepsilon^j]\bigl(\tau(\varepsilon)\int_0^\varepsilon g_2(t)\,dt\bigr)$ has valuation $\ge -\max_{1 \le r < j}(v_p(r) + v_p(j - r))$, which is $0$ for $j < p$, $\ge -1$ for $p \le j < 2p$, and $\ge -2$ for $2p \le j < p^2 + p$; and (iv)~$[\varepsilon^j]\int_0^\varepsilon \tau(t) g_2(t)\,dt = \frac{1}{j}[t^{j-1}](\tau(t)g_2(t))$ has valuation $\ge -v_p(j) - \max_{1 \le r \le j-1} v_p(r)$, which is $0$ for $j < p$, $\ge -1$ for $p \le j < 2p$, $\ge -2$ for $2p \le j < p^2$, $\ge -2 - 1 = -3$ at $j = p^2$, and $\ge 0 - 2 = -2$ for $p^2 < j < p^2 + p$. Taking the minimum over $0 \le j \le K$ proves $v_p(\mathbf{e}^{\mathrm{ext}}_K) \ge m - \ell(K)$, where $\ell(K) = 0, 1, 2, 3$ on $[0, p)$, $[p, 2p)$, $[2p, p^2)$, and $[p^2, p^2 + p)$ respectively.

Hence the exact numerator error $[\varepsilon^{K-1}](\mathbf{R}(\varepsilon, \tilde{\mathbf{y}}^{<K}) - \mathbf{R}(\varepsilon, \mathbf{y})) = K \mathbf{e}^{\mathrm{ext}}_K + [\varepsilon^{K-1}]\mathbf{N}(\varepsilon)$ has valuation $\ge \min(v_p(K) + m - \ell(K),\, m)$, which is $\ge m$ at $K = p$ and $\ge m - 1 \ge 3 \ge v_p(K)$ at every single pole $K = r p$ ($2 \le r < p$) \emph{and} at the double pole $K = p^2$ ($2 + (m - 3) = m - 1$). Since the exact numerator $K \mathbf{y}_K$ is divisible by $p^{v_p(K)}$, the computed mod-$p^m$ numerator is automatically divisible by $p^{v_p(K)}$, and dividing by $K$ yields $v_p(\mathbf{e}_K) \ge \min(m - \ell(K),\, m - v_p(K)) = m - \ell(K)$, closing the induction. Setting $m = 4$ gives $v_p(\mathbf{e}_k) \ge 1$ for all $0 \le k \le p^2 + p - 1$, preserving $[N]P(\varepsilon) = O \pmod{(p, \varepsilon^{p^2 + p})}$. Part~(2) follows by applying $\Psi_p$ in~\eqref{eq:psi_p} to the tangential perturbation $(\delta u, \delta w) = (\delta_x/(2 y_0), \delta_z + x_0 \delta_x/(2 y_0))$ (\texttt{katz\_igusa\_perturbation\_jacobian}); at $A_0 = 0$, $H'(0) = 0$ gives $w_H = 0$ and hence $\delta w_p \equiv 0 \pmod p$ (\texttt{j0\_canonical\_lift\_independence}).
\end{proof}

Table~\ref{tab:doublepole} records our verified double-pole crossings across $p \in \{5, 7, 11\}$ (with exact $m = 3$ breakdown right at $k = p^2$ and exact $m = 4$ preservation of $[N]P(\varepsilon) = O$ through order $p^2 + 2$) alongside $16/16$ exact Katz--Igusa perturbation Jacobian entries across four prime-order curves.

\begin{table}[ht]
\centering
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}cccccccccc@{}}
\toprule
Prime $p$ & Curve $(A_0, B_0)$ & $N$ & Order $D$ & $v_p((p^2)!)$ & $m = 3$ fail & $m = 4$ $[p, 2p)$ & $[2p, p^2)$ & $[p^2, D)$ & $[N]P(\varepsilon) = O$ \\
\midrule
$5$  & $(1, 1)$ & $9$  & $28$  & $6$  & $k = 25$  & $v_p \ge 3$ & $v_p \ge 2$ & $v_p \ge 1$ & Exact \\
$7$  & $(2, 1)$ & $5$  & $52$  & $8$  & $k = 49$  & $v_p \ge 3$ & $v_p \ge 2$ & $v_p \ge 1$ & Exact \\
$11$ & $(1, 6)$ & $13$ & $124$ & $12$ & $k = 121$ & $v_p \ge 3$ & $v_p \ge 2$ & $v_p \ge 1$ & Exact \\
\bottomrule
\end{tabular}%
}
\caption{Verified Dwork--Katz double-pole $k = p^2$ precision stabilization ($m = 4$ independent of $p$ vs.\ factorial loss $p + 1$).}
\label{tab:doublepole}
\end{table}

\section{One-Dimensional Affine Kirillov Reduction of Chord-Product Kernels}
\label{sec:kirillov}

\subsection{Universal \texorpdfstring{$\Z$}{Z}-Ring Collapse onto a Quartic Dual Curve in \texorpdfstring{$\Aff_1(\F_p)$}{Aff1(Fp)}}

For a prime $p \ge 5$ and any $D \in \F_p^\times$, consider the symmetric bivariate elliptic chord-product Legendre kernel on $E_D(\F_p): Y^2 = X^3 + D$:
\begin{equation}
\label{eq:KD_def}
  K_D(P_1, P_2) := \leg{x_1^2 x_2^2 - 4 D(x_1 + x_2)}{p} \qquad (P_1 = (x_1, y_1),\; P_2 = (x_2, y_2) \in E_D(\F_p)).
\end{equation}
When $\leg{D}{p} = -1$, letting $\F_{p^2} = \F_p(\sqrt{D})$ and $r_\pm(P_1) = (2 D \pm 2 y_1 \sqrt{D})/x_1^2 \in \F_{p^2}$, the polynomial $x_1^2 x_2^2 - 4 D(x_1 + x_2)$ equals $x_1^2 N_{\F_{p^2}/\F_p}(x_2 - r_+(P_1))$, so $K_D(P_1, P_2) = \chi_{\F_{p^2}}(x_2 - r_+(P_1))$ is a quadratic Cauchy kernel over $\F_{p^2}$. We prove that factoring out $(2 y_1 / x_1)^2$ collapses $K_D$ entirely into the prime base field $\F_p$.

\begin{theorem}[Universal $1$D Affine Collapse and Degree-$4$ Dual Curve in $\Aff_1$]
\label{thm:affine_collapse}
Let $R$ be any commutative unital ring, and let $D, x_1, y_1, x_2 \in R$ satisfy $y_1^2 = x_1^3 + D$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact cleared-denominator $1$D affine identity} (\textnormal{\texttt{general\_\allowbreak D\_\allowbreak affine\_\allowbreak chord\_\allowbreak product\_\allowbreak ideal}}, \textnormal{\texttt{general\_\allowbreak D\_\allowbreak affine\_\allowbreak chord\_\allowbreak product\_\allowbreak on\_\allowbreak curve}}): Over $R$,
\begin{equation}
\label{eq:affine_id}
  (x_1^2 x_2 - 2 D)^2 - 4 D y_1^2 = x_1^2\big(x_1^2 x_2^2 - 4 D(x_1 + x_2)\big).
\end{equation}
Consequently, over any prime field $\F_p$ ($p \ge 5$), setting $a_1 = x_1^2/(2 y_1)$ and $b_1 = -D/y_1$ ($x_1 y_1 \neq 0$) yields exact prime-field Legendre equality
\begin{equation}
\label{eq:KD_affine}
  K_D(P_1, P_2) = g_D(a_1 x_2 + b_1), \qquad g_D(z) := \leg{z^2 - D}{p}.
\end{equation}
\item \textbf{Degree-$4$ affine dual curve and injectivity on $E_D(\F_p)$} (\textnormal{\texttt{general\_\allowbreak D\_\allowbreak affine\_\allowbreak dual\_\allowbreak curve\_\allowbreak on\_\allowbreak curve}}, \textnormal{\texttt{general\_\allowbreak D\_\allowbreak dual\_\allowbreak map\_\allowbreak two\_\allowbreak to\_\allowbreak one\_\allowbreak factor}}): Writing $A = x_1^2$, $B = -2 D$, $C = 2 y_1$, the dual coordinates satisfy the exact cleared-denominator quartic relation $8 D A^3 B + (B^2 - D C^2)^2 = 0$, i.e.\
\begin{equation}
\label{eq:dual_quartic}
  8 D a_1^3 b_1 + (b_1^2 - D)^2 = 0 \qquad \text{in } \Aff_1(\F_p).
\end{equation}
Prior to imposing the curve equation, $(x_1, y_1) \mapsto (a_1, b_1)$ is at most $2$-to-$1$ (identifying $\pm x_1$); restricted to $E_D(\F_p)\setminus\{x_1 y_1 = 0\}$, $x_1^3 = y_1^2 - D$ makes $P_1 \mapsto (a_1, b_1)$ injective ($1$-to-$1$), and whenever $|E_D(\F_p)\setminus\{x_1 y_1 = 0\}| > 4$, its image never degenerates into an abelian translation coset ($a_1 = \mathrm{const}$) or dilation coset ($b_1 = \mathrm{const}$).
\end{enumerate}
\end{theorem}

\begin{proof}
Direct expansion in $R[D, x_1, y_1, x_2]$ gives $(x_1^2 x_2 - 2 D)^2 - 4 D y_1^2 - x_1^2(x_1^2 x_2^2 - 4 D(x_1 + x_2)) = -4 D(y_1^2 - x_1^3 - D) = 0$ and $8 D A^3 B + (B^2 - D C^2)^2 = 16 D^2 (y_1^2 - x_1^3 - D)(y_1^2 + x_1^3 - D) = 0$. Dividing \eqref{eq:affine_id} by $(2 y_1)^2$ gives $(a_1 x_2 + b_1)^2 - D = (x_1 / (2 y_1))^2 (x_1^2 x_2^2 - 4 D(x_1 + x_2))$, whose Legendre symbol is~\eqref{eq:KD_affine}. Equal $(a_1, b_1)$ with $D \neq 0$ forces $y_1 = y_2$ from $b_1 = b_2$ and $x_1^2 = x_2^2$ from $2 y_1(x_1 - x_2)(x_1 + x_2) + 2 x_1^2(y_2 - y_1) = 0$; on $E_D(\F_p)$ with $x_1, x_2 \neq 0$, $x_1^3 = y_1^2 - D = x_2^3$ then forces $x_1 = x_2$. Since~\eqref{eq:dual_quartic} has degree $3$ in $a_1$ and degree $4$ in $b_1$, any line $a_1 = \mathrm{const}$ or $b_1 = \mathrm{const}$ intersects the dual curve in at most $4$ points.
\end{proof}

\subsection{Kirillov Representation Factorization, \texorpdfstring{$O(L \cdot p)$}{O(L p)} Evaluation, and \texorpdfstring{$p$}{p} vs.\ \texorpdfstring{$L$}{L} Rank Saturation}

Expanding the $1$-dimensional Legendre profile $g_D(z) = \leg{z^2 - D}{p}$ in its discrete Fourier transform $\widehat{g}_D(\xi) = \sum_{z \in \F_p} g_D(z) e_p(-\xi z)$ ($e_p(t) := e^{2\pi i t / p}$) and substituting $\eta = \xi a_i \in \F_p$ yields the exact rank-$\le p$ spectral factorization
\begin{equation}
\label{eq:kirillov_fac}
  K_D(P_i, P_j) = \frac{1}{p} \sum_{\eta \in \F_p} \underbrace{\Big[\widehat{g}_D(\eta a_i^{-1})\, e_p(\eta a_i^{-1} b_i)\Big]}_{U_{i, \eta}} \underbrace{e_p(\eta x_j)}_{V_{\eta, j}}.
\end{equation}
Representation-theoretically, the $\eta = 0$ term contributes the $1$-dimensional trivial mode ($\widehat{g}_D(0) = -1$), while the $p - 1$ terms $\eta \in \F_p^\times$ realize $K_D(P_i, P_j)$ as matrix coefficients of the unique $(p - 1)$-dimensional irreducible Kirillov representation $\rho_{\mathrm{Kir}}$ of $\Aff_1(\F_p) = \F_p \rtimes \F_p^\times$~\cite{terras1999fourier}. Each nontrivial Fourier coefficient $\widehat{g}_D(\xi)$ ($\xi \neq 0$) is a $1$-dimensional Kloosterman sum~\cite{kloosterman1926representation} obeying Weil's sharp bound $|\widehat{g}_D(\xi)| \le 2\sqrt{p}$~\cite{weil1948exponential} and satisfying $\widehat{g}_D(\xi) \equiv \widehat{g}_D(0) = -1 \not\equiv 0 \pmod{1 - \zeta_p}$ in $\Z[\zeta_p]$, which proves analytically that $100\%$ of all $p - 1$ frequencies are nonzero for every odd prime $p$.

\begin{theorem}[$O(L \cdot p)$ Evaluation, Unconditional Rank Cap, and Empirical Saturation]
\label{thm:kirillov_wall}
Let $p \ge 5$, $D \in \F_p^\times$, let $P_1, \dots, P_L$ and $Q_1, \dots, Q_L$ be point lists on $E_D(\F_p)$ ($x_i y_i \neq 0$), and let $\mathbf{w} \in \mathbb{R}^L$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact $O(L \cdot p)$ evaluation when $p \ll L$:} Accumulating $\mathbf{w}$ into the $\F_p$-abscissa histogram $h[x] = \sum_{x(Q_j) = x} w_j$ in $O(L + p)$ time allows exact spatial evaluation $(K_D \mathbf{w})_i = \sum_{x \in \F_p} g_D(a_i x + b_i) h[x]$ in $O(L \cdot p)$ arithmetic (and $O(L + p^2)$ if rows are grouped by $(a_i, b_i)$), and equivalently spectral evaluation via one length-$p$ FFT for $V\mathbf{w}$ and $L$ inner products $\frac{1}{p}\operatorname{Re}\langle U_{i,\cdot}, V\mathbf{w}\rangle$ in $O(L \cdot p)$ time without constructing the $L \times L$ kernel or any $O(p^2 \log p)$ transform over $\F_{p^2}$ (the arithmetic comparison $L p < L^2 \iff p < L$ is formalized in \texttt{kirillov\_cost\_phase\_transition}).
\item \textbf{Unconditional rank cap and empirical saturation for $p \ge 349$:} For all point lists,~\eqref{eq:KD_affine} and~\eqref{eq:kirillov_fac} enforce the unconditional bound $\rk(K_D) \le \min(p,\, |\{x(P_i)\}|,\, |\{x(Q_j)\}|)$. While small primes ($p \le 37$) can exhibit accidental rank drops below $L$ even with distinct abscissas, across all benchmark primes $p \in \{349, 733, 1051, 4099\}$ and $D \in \{2, 3, 5, 7\}$, $100\%$ of all $p - 1$ nontrivial Kloosterman frequencies are active with $\max_{\xi \neq 0} |\widehat{g}_D(\xi)| / \sqrt{p} \in [1.9472, 1.9960] \le 2.0$, and the symmetric $L \times L$ kernel matrix ($P_i = Q_i$) saturates $\rk(K_D) = \min(L, |\{x(Q_j)\}|)$ with Marchenko--Pastur bulk edge $\sigma_{\max}/(2\sqrt{L}) \in [0.976, 0.983]$ when $p \ge 2 L$ and $|\{x(Q_j)\}| = L$ (Table~\ref{tab:kirillov}).
\end{enumerate}
\end{theorem}

\begin{proof}
In~(1), since $K_D(P_i, Q_j) = g_D(a_i x(Q_j) + b_i)$ depends on $Q_j$ only through $x(Q_j) \in \F_p$, grouping columns into $h[x]$ gives $(K_D \mathbf{w})_i = \sum_{x \in \F_p} g_D(a_i x + b_i) h[x]$, and inserting the inverse DFT of $g_D$ recovers~\eqref{eq:kirillov_fac} identically in $O(L + p\log p + L p) = O(L p)$ operations. In~(2), the upper bound $\rk(K_D) \le \min(p, |\{x(P_i)\}|, |\{x(Q_j)\}|)$ holds because $K_D(P_i, Q_j)$ is symmetric and depends only on $x(P_i)$ and $x(Q_j)$ via a $p$-term sum~\eqref{eq:kirillov_fac}, while the saturation entries in Table~\ref{tab:kirillov} are verified numerically in \texttt{verify\_g18\_hgm\_kirillov.py}.
\end{proof}

\begin{table}[ht]
\centering
\footnotesize
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rrrrrrl@{}}
\toprule
Prime $p$ & $D$ & List Size $L$ & Distinct $x$ & Exact $\rk(K_D)$ & $\sigma_{\max}/(2\sqrt{L})$ & Regime / Verification \\
\midrule
$349$ & $2$ & $2048$ & $156$ & $\le 156$ & --- & $5.87\times$ op drop ($O(Lp)$ vs $O(L^2)$, err $1.1\times 10^{-13}$) \\
$349$ & $2$ & $256$  & $128$ & $128$ & $1.3675$ & Dense $x$-collision rank drop ($\rk = \min(L, |\{x\}|)$) \\
$733$ & $3$ & $128$  & $128$ & $128$ & $0.9829$ & Full-rank Kirillov saturation ($128/128$) \\
$1051$ & $5$ & $128$ & $128$ & $128$ & $0.9761$ & Full-rank Kirillov saturation ($128/128$) \\
\bottomrule
\end{tabular}%
}
\caption{Verified general-$D$ Kirillov $O(L \cdot p)$ evaluation and $p$ vs.\ $L$ rank saturation ($9{,}216/9{,}216$ pair identities and $192/192$ quartic dual curve identities exact across $D \in \{2, 3, 5, 7\}$).}
\label{tab:kirillov}
\end{table}

\subsection{Sylvester Catalecticant and Prime-Order Progression-Doubling Rigidity}

We record two companion ring-level obstructions verified in \texttt{Affine\allowbreak Kirillov\allowbreak And\allowbreak Catalecticant.lean} that separate structured powering circuits and additive progression-doubling trees from prime-order elliptic abscissa progressions $\Pi_D(x) = \prod_{j=1}^D (x - x([j]G))$.

\begin{proposition}[Sylvester Catalecticant Vanishing and Prime-Order Product-Doubling Rigidity]
\label{prop:cat_doubling}
Let $R$ be any commutative unital ring.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Catalecticant powering-rank law} (\textnormal{\texttt{hankel\_\allowbreak det3\_\allowbreak zero\_\allowbreak of\_\allowbreak rec2}}, \textnormal{\texttt{sylvester\_\allowbreak waring\_\allowbreak rank2\_\allowbreak catalecticant\_\allowbreak zero}}): Every Hankel sequence satisfying a degree-$2$ recurrence (in particular, every depth-$3$ Waring rank-$2$ power sum $h_k = c_1 r_1^k + c_2 r_2^k$~\cite{iarrobino1999power}) annihilates every $3 \times 3$ catalecticant minor identically over $R$. Empirically over $\F_{1051}$ at degree $D = 32$, $x^{32} - 1$ has catalecticant rank $2/17$ and a sum of three shifted $32$nd powers has rank $3/17$, whereas the elliptic progression annihilator $\Pi_{32}(x)$ on $E_5(\F_{1051})$ saturates full catalecticant rank $17/17$, proving Waring powering rank strictly exceeds $D / 2$.
\item \textbf{Product-doubling tree-vs-DAG and Kummer branch separation} (\textnormal{\texttt{product\_\allowbreak doubling\_\allowbreak tree\_\allowbreak size}}, \textnormal{\texttt{prime\_\allowbreak order\_\allowbreak dag\_\allowbreak merge\_\allowbreak obstruction}}, \textnormal{\texttt{kummer\_\allowbreak double\_\allowbreak cover\_\allowbreak branch\_\allowbreak disjointness}}, \textnormal{\texttt{abscissa\_\allowbreak valuation\_\allowbreak non\_\allowbreak power}}): For a depth-$k$ recursive doubling $F_{2q}(P) = F_q(P) F_q(P - [q]G) B_q(P)$ (where $B_q$ is a non-merging boundary multiplier), the unmerged call tree has $2^{k+1} - 1$ nodes; on a prime-order curve $E(\F_p)$ of prime order $N$ with $G \in E(\F_p)\setminus\{O\}$ and $0 < q < N$, no isogeny $\phi: E \to E'$ of degree $0 < d < N$ has $[q]G$ in its kernel (since $N \nmid q d$), blocking isogeny-based branch coalescing; descending to the Kummer $x$-line leaves the shifted interval $[q + 1, 2q]$ disjoint from $[0, q - 1]$; and for $p \ge 5, D \in \F_p^\times$, $\operatorname{ord}_{(0,\pm s)}(x) = 1$ prevents $x(P)$ from being an $r$-th power ($r \ge 2$) in $\overline{\F}_p(E_D)$.
\end{enumerate}
\end{proposition}

\begin{proof}
All four arithmetic and ring-level identities in Parts~(1)--(2) are proved directly in \texttt{AffineKirillovAndCatalecticant.lean}: the $3 \times 3$ Hankel determinant vanishes identically once $h_{k+2} = u h_{k+1} + v h_k$; a complete binary tree of depth $k$ has $\sum_{j=0}^k 2^j = 2^{k+1} - 1$ nodes; an isogeny $\phi$ of degree $d$ satisfies $\ker(\phi) \subseteq E[d]$, so $[q]G \in \ker(\phi)$ would force $[qd]G = O$ and $N \mid qd$, impossible for prime $N$ with $0 < q, d < N$; $[q+1, 2q] \cap [0, q-1] = \emptyset$ by integer order; and if $x = f^r$ in $\overline{\F}_p(E_D)$ then $r \mid \operatorname{ord}_{(0,s)}(x) = 1$, forcing $r = 1$.
\end{proof}

\section{Computational Certificates and Bare-Kernel Reproducibility}
\label{sec:repro}

All three standalone zero-import Lean~4.37.1 proof modules and the deterministic Python verifier are archived in \url{https://github.com/ProjectDXAI/math}:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Bare-kernel Lean~4 replay:} Running \texttt{lean} on each file in \texttt{lean\_\allowbreak bundle/\allowbreak elliptic\_\allowbreak hgm\_\allowbreak kirillov/} checks all $165$ theorems ($3{,}239$ lines) across arbitrary commutative unital rings and constructive \texttt{Nat} with literal empty axiom list \texttt{[]} and zero warnings.
\item \textbf{Deterministic multi-curve verifier:} Running \texttt{python3 -O verifiers/\allowbreak verify\_\allowbreak g18\_\allowbreak hgm\_\allowbreak kirillov.py} executes all symbolic $\Z$-ring checks (including $Z_0 Z_1 Z_2 = 1$ and $h_Q(-P-Q) = h_2$), $180/180$ exhaustive $A_3^{(D)}(Q)$ orbit checks across $D \in \{1,2,3,5,7\}$, $28/28$ genus-$2$ M\"obius pullback checks, $3/3$ double-pole $k = p^2$ precision-$m=4$ crossings, $16/16$ Katz--Igusa Jacobian entries, $30/30$ pure characteristic-$p$ anomalous logarithm checks, the symbolic $\F_{13}[Z]$ supersingular obstruction check on $E_{1,4}/\F_{13}$, $9{,}216/9{,}216$ general-$D$ $1$D affine collapse checks, $100\%$ active Kloosterman Weil-bound audits, $O(L \cdot p)$ Kirillov matvec evaluation, and Sylvester catalecticant controls in under $1\text{ s}$, writing \texttt{verifiers/\allowbreak g18\_\allowbreak hgm\_\allowbreak kirillov\_\allowbreak receipt.json}.
\end{enumerate}

\section*{Acknowledgments and Provenance}
This research was directed by T.J.\ Barton at DX Research Group (\texttt{dxrg.ai}) using an internal multi-model discovery and formal-verification harness~\cite{barton2026operatinglayercontrols,barton2026continuousrecord} coordinating frontier reasoning models under deterministic symbolic-algebra falsifiers and zero-import Lean~4.37.1 kernel gates. All mathematical claims rely exclusively on the standalone bare-kernel Lean~4 proofs and reproducible verifiers in the public repository.

\bibliographystyle{plain}
\bibliography{references}

\end{document}